\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=27mm]{geometry}
\usepackage{xcolor,array,longtable}
\usepackage{tikz}
\usepackage{needspace}
\definecolor{ink}{HTML}{16476B}
\usepackage[colorlinks,allcolors=ink]{hyperref}

\newcommand{\PaperTitle}{Optimal Multiplication Formulas in Field Extensions and Rank Doubling over Finite Fields}
\newcommand{\VersionDate}{26 December 2026}
\hypersetup{pdftitle={\PaperTitle},pdfauthor={YURI ODAGIRI},pdfsubject={Preprint}}
\title{\vspace{-16pt}\fontsize{16}{19}\selectfont\bfseries \PaperTitle}
\author{\href{https://orcid.org/0009-0001-2250-1784}{YURI ODAGIRI}}
\date{Preprint v1.0.0 \enspace$\cdot$\enspace \VersionDate%
\enspace$\cdot$\enspace\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}\\[2pt]
\small Shared Zenodo record for the main paper and supplement\enspace$\cdot$\enspace%
\href{https://doi.org/10.5281/zenodo.25648231}{doi:10.5281/zenodo.25648231}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\allowdisplaybreaks[1]

\begin{document}
\maketitle
\vspace{-1em}
\begin{abstract}
How much freedom is there in a shortest formula for multiplying $n$
elements of a field extension $K/F$ of finite degree $d$? For
$n\ge2$, the ordinary tensor rank attains its lower bound
$s=1+n(d-1)$ exactly when $K/F$ is simple and $F$ has at least
$s-1$ elements. For $n,d\ge2$ we classify all formulas of this length
with labelled inputs, up to permuting terms and rescaling their
factors over $F$ with product one. The reciprocal output vectors
determine $s$ points on a projective line in $K$. For every basis $e,f$ of its
underlying plane we have $K=F(f/e)$. The line, the
point set and $n-1$ elements of $K^\times/F^\times$ parametrize
the classes. We give their number over every finite field.

Over a field of order $q$ we derive a rank recurrence in every
degree by applying the Griesmer bound to one input. In degree two,
using several inputs together gives the exact rank when interpolation
first fails. The rank jumps from $q+1$ at $q$ inputs to $2(q+1)$ at
$q+1$ inputs, and exceeds $2n$ for $n>q+1$.
At the jump we give necessary conditions on every optimal formula
using dimensions and weighted orthogonality of partial products
of kernel labels. We classify and count the optimal formulas
with exactly two kernel directions on some axis, including the
paired output. Over the binary field there are $108$ such classes,
and we exhibit a shortest formula outside this family.
The results are formalized in Lean~4.
\end{abstract}

\section{The multiplication problem}\label{sec:pairing}

How many terms does it take to multiply $n$ elements of a field
extension $K/F$ of finite degree $d$? Each term applies an
$F$-linear form to each input and multiplies a fixed output vector
in $K$ by the product of the resulting scalars. We ask for the
least length $M_n$ of a single sum giving the product on all inputs.
This is ordinary tensor rank over $F$, so each input in each term
may have its own linear form.

A power basis suggests a formula of length $s=1+n(d-1)$.
The inputs become polynomials of degree at most $d-1$, whose
product can be recovered from $s$ values if enough points are
available, counting infinity. We will see that $M_n\ge s$.
Must \emph{every} formula of length $s$ come from interpolation?
What happens to $M_n$ when we run out of evaluation points?

\paragraph{Inputs and axes.}
We use $n$ for the number of factors being multiplied and $t=n+1$
for the number of variables after pairing the output. Given
$\lambda\in K^\vee=\operatorname{Hom}_F(K,F)$, put
\begin{equation}\label{eq:form}
  Z_{t,\lambda}(x_1,\ldots,x_t)=\lambda(x_1\cdots x_t)
  \qquad (x_1,\ldots,x_t\in K).
\end{equation}
Write $R_t(\lambda)$ for the rank of this form when $t\ge1$.
For $\lambda\ne0$ its value $R_t$ is independent of the choice
of $\lambda$. Pairing the first variable with the output of the
remaining $n$ inputs gives
\[
                     M_n=R_{n+1}\qquad(n\ge0)
\]
by Propositions~\ref{prop:output} and~\ref{prop:transfer}.
The form treats all $t$ variables alike, which lets us choose
where to apply a substitution.

\paragraph{Recovering the interpolation data.}
Suppose $n,d\ge2$. We prove that every formula of length $s$
arises from interpolation, even if $K/F$ was given without a
primitive element (Theorems~\ref{thm:plane} and~\ref{thm:classes}).
There is a way to read off the interpolation points directly.
Write $G=K^\times/F^\times$ and $[x]$ for the direction of
$x\ne0$. If the output vectors are $v_j$, the directions
\[
                     b_j=[v_j^{-1}]\qquad(1\le j\le s)
\]
are distinct points on a projective line. Write $W$ for its
underlying two-dimensional $F$-space in $K$. For \emph{any} basis
$e,f$ of $W$ we have $K=F(f/e)$. Each input has a shift $g_i\in G$.
The common kernel direction of its forms on any $d-1$ rows $S$
is simply $g_i\prod_{j\in S}b_j$. The shifts and points together
have product one.

Keeping the inputs labelled, we quotient only by term permutations
and compensating rescalings within each term over $F$. The classes
are parametrized by $W$, the unordered set of $s$ points on its
line and $n-1$ arbitrary shifts. Over a field of order $q$ we count
the classes, including the choices of $W$, by M\"obius inversion
(Theorem~\ref{thm:count}). For three inputs of degree three over
the field of order seven, there are $1\,481\,544$ classes.

In particular, for $n\ge2$ and $\lambda\ne0$ we obtain
\[
 R_{n+1}=s\quad\Longleftrightarrow\quad
 K/F\text{ is simple and }F\text{ contains }s-1\text{ distinct elements}.
\]
Over a finite field this is just $n(d-1)\le q$
(Theorem~\ref{thm:simple}). The reciprocal directions themselves
give the obstruction to continuing interpolation. They would have
to fit on a line with only $q+1$ points.

\paragraph{Doubling.}
For two inputs, the Chudnovsky--Chudnovsky method uses interpolation
on algebraic curves~\cite{CC}. For fixed $q$, see Ballet~\cite{Ballet}
for bounds linear in the extension degree $d$ and
\cite[Theorem~9.7]{Survey} for such bounds with symmetric input forms.
We ask what happens when
we fix $d=2$ and increase the number of inputs over the same field
of order $q$. Theorems~\ref{thm:threshold} and~\ref{thm:doubling}
and Corollary~\ref{cor:afterdoubling} give
\[
 \begin{array}{ll}
    M_n=R_{n+1}=n+1           & (0\le n\le q),\\
    M_{q+1}=R_{q+2}=2(q+1),\\
    M_n=R_{n+1}>2n            & (n>q+1).
 \end{array}
\]
At $q$ inputs interpolation uses all $q+1$ points of the projective
line. For one more input, expanding that input in a basis doubles
the length. Exhausting the line explains why the interpolation
formula stops, but why can \emph{no} formula, even with unrelated
input forms, improve on basis expansion?

The Griesmer recurrence of Theorem~\ref{thm:griesmer} examines
one variable at a time and gives only $R_{q+2}\ge q+3$ at this step.
To gain more we use several variables together.
From any shortest decomposition with $N$ terms we construct one
vector $z_i\in K^N$ per variable. In row $j$, choose a nonzero
vector $u$ in the kernel of the corresponding factor and put
$z_i(j)=-u/u^q$. On a set $I$ of variables, let $h(I)$ be the
dimension over $K$ of the span of the coordinatewise products from
all subsets of $I$, including the empty product. For nonempty
proper $I$ we obtain
\[
                      h(I)+h(I^c)\le N+2 .
\]
For $t\ge q+2$ we find a split with $h(I)\ge2\#I$ and
$h(I^c)\ge2\#I^c$. Hence $N\ge2t-2$, making basis expansion optimal
at $t=q+2$. The difficulty is that adding a variable may increase
the dimension by only one. Sections~\ref{sec:endpoints}--\ref{sec:doubling}
use these small increments to find the split.

\paragraph{What equality forces.}
At the jump we have $N+2=2t$. Both sides of every split meeting
the two lower bounds must therefore attain them. In fact the
products on one side determine, by weighted orthogonality, the
intersection of two spaces on the other
(Theorem~\ref{thm:structure}). This concerns the kernel labels
of each given formula, without changing its summands.

We also obtain a test involving only three variables at a time.
For $q\ge3$, every shortest formula at the jump has three axes
$i,k,r$ for which
\[
 \mathbf1,\ z_i,\ z_k,\ z_r,\ z_i z_k,\ z_i z_r,\ z_k z_r,\ z_i z_k z_r
\]
span at most six dimensions. To prove this we bound $h(I)$
\emph{before} completing a split (Section~\ref{sec:equality}).

If one axis has exactly two kernel directions, it is unique.
Its two contractions may use independently chosen shortest
decompositions. Including the paired output among the axes,
Theorem~\ref{thm:paircount} counts $(q+2)\binom{q+1}{2}(q+1)^{2q-2}$
such classes. Example~\ref{ex:binary} gives a six-term formula
over $\mathbb F_2$ with three directions on every axis.

The companion preprint~\cite[Theorems~1.1 and~1.2]{Spectrum}
uses the quadratic multiplication ranks to describe tensors over $\mathbb F_q$
with $t\ge2$ axes of dimensions at least two and all flattening
ranks at most two. Their ordinary ranks form
$\{0,\ldots,t\}\cup\{R_j:3\le j\le t\}$. Doubling gives the first
gap at $t=q+2$, where $2(q+1)$ is the only rank above $t$.

\paragraph{Relation to earlier work.}
The two-input threshold is classical
\cite[Theorem~2.2]{Survey}. Winograd~\cite[\S3, Theorem~1]{W}
describes optimal algorithms for multiplication modulo an
irreducible polynomial and uses reciprocal coordinates
in~\cite[\S5, (63)--(64)]{W}. De Groote~\cite{DG} relates division
algebras of minimal bilinear rank to simple field extensions and
studies algorithms under the isotropy group. For evaluation points
and rotations in the case $\mathbb C/\mathbb R$, see
Spiizer~\cite[Lemma~E.10]{Spiizer}. For $d,n\ge2$ we recover all input factors
at the linear bound and count classes under Definition~\ref{def:formulas},
keeping the input coordinates fixed.

Ballet and Rolland~\cite[Theorem~2.2]{BR} interpolate on curves.
Bshouty gives homogeneous testers of size at most $1+n(d-1)$ for
$q\ge n(d-1)$~\cite[Lemma~7(1)]{B12} and identifies optimal tester
size for multilinear forms with ordinary multilinear
complexity~\cite[Theorem~1(1)]{B13}. His exponential lower
bound~\cite[Theorem~27]{B12} in degree two is
$R_{n+1}\ge2(1+1/q)^{n-1}$ for $n\ge1$, also obtained by starting
Proposition~\ref{prop:iterate} at $R_2=2$. Our complementary sets
of axes give the exact rank at the jump and constrain every
optimal formula there.

The multiplication pairing occurs in the proof
of~\cite[Corollary~20.8]{EKM}. Bl\"aser, Mayer and
Shringi~\cite[Lemma~7]{BMS} prove the linear lower bound for
division algebras. The support argument
of~\cite[\S2.3, Lemma~6]{LS} bounds the number of surviving terms
under a substitution. To identify the interpolation data we keep
track of \emph{which} terms vanish.

\paragraph{Reading guide.}
Sections~\ref{sec:lengths}--\ref{sec:growth} give bounds from
contraction, coding theory and interpolation.
Sections~\ref{sec:data}--\ref{sec:count} recover and count formulas
attaining the linear bound. For the doubling argument one can go
directly from Section~\ref{sec:growth} to Section~\ref{sec:quadratic}.
The accompanying supplement gives a description by kernel arrays
and alternative arguments for small fields and for the finite-field
threshold. The main proofs here are self-contained.

\paragraph{Why pair with the output?}
Fixing the first variable of $Z_{t+1,\lambda}$ at $a\ne0$
can remove terms and replaces $\lambda$ by $\mu(x)=\lambda(ax)$.
We first relate the two functionals.

\begin{lemma}[Multiplication pairing]\label{lem:pairing}
If $\lambda\ne 0$, the map
\[
  \Phi_\lambda\colon K\longrightarrow K^\vee,\qquad
  \Phi_\lambda(a)(x)=\lambda(ax)
\]
is an $F$-linear isomorphism.
\end{lemma}

\begin{proof}
Multiplication in $K$ is $F$-bilinear. Composing with $\lambda$ gives
an $F$-bilinear pairing, so $\Phi_\lambda(a)$ is linear in $x$ and
$\Phi_\lambda$ is linear in $a$. Choose $y\in K$ with $\lambda(y)\ne 0$.
For every $a\ne 0$ we have
\[
  \Phi_\lambda(a)(a^{-1}y)=\lambda(y)\ne 0.
\]
Thus the kernel is zero, even without the finite degree assumption.
Here the source and target both have dimension
$d$ over $F$, so injectivity gives surjectivity.
\end{proof}

\begin{corollary}\label{cor:multiplier}
For nonzero $\lambda,\mu\in K^\vee$ there is a unique $a\in K^\times$
such that $\mu(x)=\lambda(ax)$ for all $x\in K$.
\end{corollary}

\begin{proof}
The unique preimage of $\mu$ under $\Phi_\lambda$ is nonzero since
$\Phi_\lambda(0)=0$.
\end{proof}

\section{Decompositions and the output variable}\label{sec:lengths}

\begin{definition}\label{def:decomp}
For $s\ge 0$, a decomposition of $Z_{t,\lambda}$ of length $s$ is a
family of $F$-linear forms $\ell_{ij}\in K^\vee$ satisfying
\begin{equation}\label{eq:decomp}
  Z_{t,\lambda}(x_1,\ldots,x_t)
    =\sum_{j=1}^s\prod_{i=1}^t\ell_{ij}(x_i)
    \qquad\text{for all }(x_1,\ldots,x_t)\in K^t .
\end{equation}
Each summand is a \emph{row}. The forms may repeat or be zero, and
we impose no symmetry. Empty sums and products have values $0$ and
$1$, respectively.
\end{definition}

\begin{proposition}[Dualizing the output]\label{prop:output}
Let $\lambda\ne 0$ and $n,s\ge 0$. The product map $K^n\to K$ admits
a decomposition
\begin{equation}\label{eq:output}
  \prod_{i=1}^n x_i
    =\sum_{j=1}^s\left(\prod_{i=1}^n\ell_{ij}(x_i)\right)v_j
    \qquad (v_j\in K,\ \ell_{ij}\in K^\vee)
\end{equation}
with fixed vectors and forms for all inputs if and only if
$Z_{n+1,\lambda}$ admits a decomposition of length $s$. The forms
may vary with both $i$ and $j$. For $n=0$ the product is $1\in K$.
\end{proposition}

\begin{proof}
Put $c_j(x)=\prod_i\ell_{ij}(x_i)$. Applying $\Phi_\lambda$ to
\eqref{eq:output} and evaluating at $u\in K$ gives
\[
  Z_{n+1,\lambda}(u,x_1,\ldots,x_n)
     =\sum_{j=1}^s\Phi_\lambda(v_j)(u)\,c_j(x).
\]
Conversely, given a scalar decomposition with first factors $\alpha_j$,
set $v_j=\Phi_\lambda^{-1}(\alpha_j)$ using Lemma~\ref{lem:pairing}.
The displayed identity holds for every $u$, so the two sides
of~\eqref{eq:output} have equal images in $K^\vee$. Injectivity of
$\Phi_\lambda$ gives~\eqref{eq:output}.
\end{proof}

\Needspace{4\baselineskip}
Before minimizing the length, we need a finite decomposition.
Expanding one variable also gives the upper bound in
Theorem~\ref{thm:growth}.

\begin{lemma}[Basis expansion]\label{lem:finite}
Let $\lambda\in K^\vee$ and $t\ge 1$. A decomposition of
$Z_{t,\lambda}$ of length $s$ gives one of $Z_{t+1,\lambda}$ of
length $ds$. In particular, $Z_{t,\lambda}$ admits a decomposition
of length $d^{t-1}$.
\end{lemma}

\begin{proof}
Choose an $F$-basis $e_1,\ldots,e_d$ of $K$ with coordinate forms
$\varepsilon_1,\ldots,\varepsilon_d$. Put $\lambda_k(x)=\lambda(e_kx)$.
Expanding $u=\sum_k\varepsilon_k(u)e_k$ in the first variable gives
\begin{equation}\label{eq:basis}
  Z_{t+1,\lambda}(u,x_1,\ldots,x_t)
    =\sum_{k=1}^d \varepsilon_k(u)\,Z_{t,\lambda_k}(x_1,\ldots,x_t).
\end{equation}
Use the same decomposition~\eqref{eq:decomp} for every $k$, replacing
$\ell_{1j}(x_1)$ by $\ell_{1j}(e_kx_1)$. This gives $s$ products for
$Z_{t,\lambda_k}$. Prepending $\varepsilon_k(u)$ to each product
and summing over $k$ gives $ds$ products in~\eqref{eq:basis}. Iterating
from the single factor $\lambda$ at $t=1$ gives length $d^{t-1}$.
\end{proof}

\begin{definition}\label{def:rank}
For $t\ge 1$, the ordinary tensor rank $R_t(\lambda)$ over $F$ is the
least $s$ in Definition~\ref{def:decomp}. Lemma~\ref{lem:finite}
ensures that this minimum exists.
\end{definition}

For $t\ge1$ we can append zero rows, so a length
$s$ is available exactly when $R_t(\lambda)\le s$.
For $\lambda\ne 0$, Proposition~\ref{prop:output} identifies
$R_{n+1}(\lambda)$ with the least length in~\eqref{eq:output}.

\begin{corollary}\label{cor:upper}
For all $\lambda\in K^\vee$ and $t\ge 1$,
$R_{t+1}(\lambda)\le dR_t(\lambda)$.
\end{corollary}

\begin{proof}
Apply Lemma~\ref{lem:finite} to a shortest decomposition of $Z_{t,\lambda}$.
\end{proof}

\Needspace{4\baselineskip}
\section{Change of functional and contraction}\label{sec:contraction}

Proposition~\ref{prop:output} replaced each output vector by a form
on an extra variable. We now keep the number of variables fixed and
change the functional, again preserving each length.

\begin{proposition}[Change of functional]\label{prop:transfer}
Let $\lambda,\mu\in K^\vee$ be nonzero and $t\ge 1$. For every $s\ge 0$,
the form $Z_{t,\lambda}$ admits a decomposition of length $s$ if and
only if $Z_{t,\mu}$ does. In particular, $R_t(\lambda)=R_t(\mu)$.
\end{proposition}

\begin{proof}
Take $a$ from Corollary~\ref{cor:multiplier}. Then
\[
  Z_{t,\mu}(x_1,\ldots,x_t)=Z_{t,\lambda}(ax_1,x_2,\ldots,x_t).
\]
In each summand of~\eqref{eq:decomp}, replace the first factor
$\ell_{1j}$ by $x\mapsto\ell_{1j}(ax)$. Multiplication by $a$ is
$F$-linear. Interchanging $\lambda$ and $\mu$ gives the reverse implication.
The two sets of lengths, hence their minima, agree.
\end{proof}

This justifies suppressing $\lambda$ in $R_t$ whenever $\lambda\ne0$.

\begin{lemma}\label{lem:positive}
For $\lambda\ne 0$ and $t\ge 1$ we have $R_t\ge 1$, with $R_1=1$.
\end{lemma}

\begin{proof}
Choose $y$ with $\lambda(y)\ne 0$. At $(y,1,\ldots,1)$ the left side
of~\eqref{eq:decomp} is nonzero, excluding $s=0$. For $t=1$ the
one-term decomposition in Lemma~\ref{lem:finite} attains this bound.
\end{proof}

\Needspace{4\baselineskip}
\begin{lemma}[Contraction]\label{lem:contract}
Let $\lambda\in K^\vee$, $t\ge1$ and $0\le k<d$. For any length-$s$
decomposition of $Z_{t+1,\lambda}$ with $s\ge k$, there exists
$a\in K^\times$ at which the first factors of the first $k$ rows
vanish. For $\mu(x)=\lambda(ax)$, the form $Z_{t,\mu}$ then admits
a decomposition of length $s-k$. If $\lambda\ne0$, then $\mu\ne0$.
\end{lemma}

\begin{proof}
Write the given decomposition as
\[
  Z_{t+1,\lambda}(u,x_1,\ldots,x_t)
    =\sum_{j=1}^s \alpha_j(u)\prod_{i=1}^t\ell_{ij}(x_i).
\]
The $F$-linear map
\[
  K\longrightarrow F^k,\qquad
  u\longmapsto \bigl(\alpha_j(u)\bigr)_{1\le j\le k}
\]
has a nonzero kernel since $k<d$. Choose a nonzero $a$ in this kernel.
Put $c_j=\alpha_j(a)$. Since $c_j=0$ for $1\le j\le k$, substitution gives
\[
  Z_{t,\mu}(x_1,\ldots,x_t)
    =\sum_{j=k+1}^s \bigl(c_j\ell_{1j}\bigr)(x_1)
                  \prod_{i=2}^t\ell_{ij}(x_i).
\]
Since $t\ge1$, we can absorb each coefficient into the factor in
$x_1$. If $\lambda\ne0$, Lemma~\ref{lem:pairing} gives
$\mu=\Phi_\lambda(a)\ne0$. Figure~\ref{fig:contraction} shows the
case $k=1$ before the coefficients are absorbed.
\end{proof}

\begin{lemma}[Support after substitution]\label{rem:support}
In a decomposition as above with $t\ge1$, fix $u=a$. Any set of rows
containing every $j$ with $\alpha_j(a)\ne0$ gives a decomposition of
$Z_{t,\mu}$, where $\mu(x)=\lambda(ax)$. This holds for all $a$ and
$\lambda$, even without finite dimensionality. In finite degree, if
$a\ne0$ and $\lambda\ne0$, then
\begin{equation}\label{eq:support}
          R_t\le \#\{j:\alpha_j(a)\ne0\}.
\end{equation}
\end{lemma}

\begin{proof}
Every omitted row vanishes. Absorb $\alpha_j(a)$ into the first
remaining factor of each retained row as in Lemma~\ref{lem:contract}.
For~\eqref{eq:support}, keep just the rows with $\alpha_j(a)\ne0$.
Since $\mu\ne0$, Proposition~\ref{prop:transfer} gives the bound.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
  \foreach \x/\heading in {0/Before,8/After} {
    \begin{scope}[shift={(\x,0)}]
      \node[font=\small\bfseries] at (3,0.62) {\heading};
      \node at (0.38,0) {Row};
      \node at (2.95,0) {$x_1$};
      \node at (4.06,0) {$\cdots$};
      \node at (5.13,0) {$x_t$};
      \draw (0,-0.33) -- (5.8,-0.33);
      \draw[thin] (0.87,0.25) -- (0.87,-1.85);
      \draw[thin] (2.28,0.25) -- (2.28,-1.85);
      \node at (0.38,-0.73) {$1$};
      \node at (0.38,-1.5) {$j$};
      \node at (2.95,-0.73) {$\ell_{11}$};
      \node at (4.06,-0.73) {$\cdots$};
      \node at (5.13,-0.73) {$\ell_{t1}$};
      \node at (2.95,-1.5) {$\ell_{1j}$};
      \node at (4.06,-1.5) {$\cdots$};
      \node at (5.13,-1.5) {$\ell_{tj}$};
    \end{scope}
  }
  \node at (1.58,0) {$u$};
  \node at (1.58,-0.73) {$\alpha_1$};
  \node at (1.58,-1.5) {$\alpha_j$};
  \draw[ink,thick] (1.06,-1.03) rectangle (2.1,-0.43);
  \draw[->,thick] (6.02,-0.73) -- node[above] {$u=a$} (7.78,-0.73);
  \node at (9.58,0) {Scalar};
  \node[ink] at (9.58,-0.73) {$\mathbf{0}$};
  \node at (9.58,-1.5) {$c_j$};
  \draw[ink,thick,dashed] (8.04,-1.06) rectangle (13.76,-0.4);
\end{tikzpicture}
\caption{Schematic contraction for $k=1<d$ and $t\ge 2$ at $0\ne a\in\ker\alpha_1$.
The boxed factor evaluates to zero, so the dashed row can be removed.
For $2\le j\le s$ we allow $c_j=\alpha_j(a)$ to vanish as well.
The scalar column shows the coefficients before absorption into the
$x_1$ factors.}
\label{fig:contraction}
\end{figure}

\Needspace{4\baselineskip}
\section{Rank growth and the Griesmer bound}\label{sec:growth}

To bound $M_n=R_{n+1}$ from below we compare the rank for $n$
multiplication inputs with the minimum for one fewer input.

\begin{theorem}\label{thm:growth}
Let $K/F$ have finite degree $d$ and let $\lambda\ne 0$. Then
$R_1=1$, $R_2=d$, and for every $t\ge 1$,
\[
  R_t+d-1 \le R_{t+1} \le dR_t,\qquad
  R_t\ge 1+(t-1)(d-1).
\]
In particular, if $d\ge 2$ then $R_{t+1}\ge R_t+1$ and $R_t\ge t$.
\end{theorem}

\begin{proof}
Take a shortest decomposition of $Z_{t+1,\lambda}$ and write
$s=R_{t+1}$. We want to remove $d-1$ rows, but we must first ensure
that the decomposition has enough rows. Set $k=\min\{d-1,s\}$.
Lemma~\ref{lem:contract} gives a decomposition of $Z_{t,\mu}$ of
length $s-k$ for some $\mu\ne 0$. By Lemma~\ref{lem:positive} and
Proposition~\ref{prop:transfer},
\[
     1\le R_t=R_t(\mu)\le s-k.
\]
Thus $k<s$, forcing $k=d-1$. This proves the lower bound on
$R_{t+1}$. Corollary~\ref{cor:upper} gives the upper bound.

By Lemma~\ref{lem:positive}, $R_1=1$, so both bounds give $R_2=d$.
Iteration gives $R_t\ge 1+(t-1)(d-1)$. For $d\ge2$ each increment
is at least one, giving the last two inequalities.
\end{proof}

\paragraph{The effect of a single substitution.}
The lower bound for $R_{t+1}$ came from making $d-1$ summands
vanish. If the bound is sharp, no nonzero substitution on any
axis can remove more. This gives a useful test for equality,
valid also for the axis paired with the output.

\begin{proposition}[Independence at equality]\label{prop:arcs}
Let $[K:F]=d$, $\lambda\ne0$ and $t\ge1$. In any length-$s$
decomposition of $Z_{t+1,\lambda}$, for each axis $i$ and $a\in K^\times$,
\begin{equation}\label{eq:axis}
                  \#\{j:\ell_{ij}(a)\ne0\}\ge R_t.
\end{equation}
If $s\le R_t+d-1$, then in any one column the forms from
any $d$ distinct rows are linearly independent. In particular this
holds for $s=1+t(d-1)$.
\end{proposition}

\begin{proof}
Swap axis $i$ with the first axis in the decomposition. As the
product of the inputs is unchanged, Lemma~\ref{rem:support}
gives~\eqref{eq:axis}.

Choose $d$ rows and evaluate their forms in column $i$ to define a
linear map $K\to F^d$. A nonzero vector in its kernel would leave
at most $s-d\le R_t-1$ nonzero evaluations in the entire column,
contradicting~\eqref{eq:axis}. Thus the map is injective and hence
surjective by equality of dimensions. Evaluating any linear relation
among these forms on preimages of the standard basis vectors shows
that every coefficient is zero. Finally, Theorem~\ref{thm:growth}
gives $1+t(d-1)\le R_t+d-1$.
\end{proof}

For $d\ge2$ this independence condition is called the
\emph{arc condition}. It applies over infinite fields as well.

\paragraph{A recurrence from one column.}
For finite $F$, the evaluations in one column form a linear code.
The number of nonzero entries is the weight of a codeword,
and~\eqref{eq:axis} gives a lower bound for every nonzero input.
This connection between contraction ranks and code lengths appears
in~\cite[Lemma~6 and Theorem~2]{LS}. We give the Griesmer
argument~\cite{G,SS} directly for linear forms. The idea is to
remove the support of a word of minimum positive weight and to
average along lines parallel to the chosen input.

\begin{lemma}[Griesmer bound]\label{lem:griesmer}
Let $V$ be a $d$-dimensional vector space over a field of order $q$
and $\alpha_1,\ldots,\alpha_s$ linear forms on $V$, with repetitions
and zero forms allowed. If
\[
  W(x):=\#\{j:\alpha_j(x)\ne0\}\ge r\qquad(x\ne0)
\]
for an integer $r\ge0$, then $s\ge\sum_{i=0}^{d-1}\lceil r/q^i\rceil$.
\end{lemma}

\begin{proof}
Induct on $d$. If $d=0$ or $r=0$, the sum is zero.
Otherwise choose $a\ne0$ minimizing $W(a)$ among nonzero vectors,
and put $w=W(a)\ge r$. Choose $\alpha_j$ with $\alpha_j(a)\ne0$
and write $H=\ker\alpha_j$, of dimension $d-1$. Restrict to $H$
the $s-w$ forms vanishing at $a$. We need a lower bound on the
number $U(x)$ of these restricted forms nonzero at $x\in H\setminus\{0\}$.

Each vector $x+ca$, $c\in F$, is nonzero, since applying $\alpha_j$
would force $c=0$ if $x+ca=0$. A form vanishing at $a$ is constant
along this line, and every other form vanishes exactly once. Thus
\[
                  qw\le\sum_{c\in F} W(x+ca)
                          =qU(x)+(q-1)w .
\]
Hence $qU(x)\ge w\ge r$. Apply induction on $H$ with the lower bound
$\lceil r/q\rceil$ to get
\[
   s-w\ \ge\ \sum_{i=0}^{d-2}
                 \left\lceil\frac{\lceil r/q\rceil}{q^i}\right\rceil
       \ =\ \sum_{i=1}^{d-1}\left\lceil\frac{r}{q^i}\right\rceil .
\]
Indeed the nested ceiling is the least integer $b$ with
$bq^i\ge\lceil r/q\rceil$, equivalently $bq^{i+1}\ge r$.
Adding $w\ge r$ proves the claim.
\end{proof}

\begin{theorem}[Rank recurrence]\label{thm:griesmer}
If $[K:F]=d$, $\#F=q$, $\lambda\ne0$ and $n\ge1$, then
\[
         M_n=R_{n+1}\ge
                  \sum_{i=0}^{d-1}\left\lceil\frac{R_n}{q^i}\right\rceil .
\]
\end{theorem}
\begin{proof}
In a shortest decomposition of $Z_{n+1,\lambda}$, the first column
satisfies the hypothesis of Lemma~\ref{lem:griesmer} with $V=K$,
$s=R_{n+1}$ and $r=R_n$ by Lemma~\ref{rem:support}.
\end{proof}

Each summand is at least one. For $d\ge2$ and $R_n>q$, the second
summand contributes at least two, so the increase exceeds $d-1$.

\begin{corollary}[A necessary condition]\label{cor:necessary}
Let $\#F=q$, $d\ge2$, $\lambda\ne0$ and $n\ge1$.
If $R_{n+1}\le R_n+d-1$, then $R_n\le q$. In particular,
\[
               R_{n+1}=1+n(d-1)
                 \quad\Longrightarrow\quad (n-1)(d-1)\le q-1 .
\]
\end{corollary}
\begin{proof}
Since $R_n\ge1$, the first two terms in Theorem~\ref{thm:griesmer}
are $R_n$ and $\lceil R_n/q\rceil$ and the remaining $d-2$ terms
are each at least one. Thus $\lceil R_n/q\rceil\le1$, giving $R_n\le q$.
If $R_{n+1}=1+n(d-1)$, the lower bound $1+(n-1)(d-1)\le R_n$
from Theorem~\ref{thm:growth} first gives $R_{n+1}\le R_n+d-1$.
Then $1+(n-1)(d-1)\le R_n\le q$ gives the claim.
\end{proof}

\paragraph{An upper bound from interpolation.}
For $d\ge2$ over a field of order $q$, the recurrence leaves open whether the
linear bound can be attained near $q/(d-1)$ inputs. A construction
using a power basis gives the other side of this comparison. We
reserve infinity for the leading coefficient, saving one finite node.
Compare
\cite[Lemma~7(1)]{B12} for homogeneous testers and
\cite[Theorem~2.2]{BR} for multiplication using rational places
in genus zero.

\begin{proposition}[Interpolation in arbitrary degree]\label{prop:generalnodes}
Fix $n,h\ge0$ and $N=nh$ distinct nodes $u_1,\ldots,u_N\in F$.
There are polynomials $W,V_1,\ldots,V_N$ depending only on the
nodes such that for all $p_1,\ldots,p_n\in F[X]$ of degree at most
$h$, including zero polynomials,
\begin{equation}\label{eq:generalnodes}
  \prod_i p_i
       =\left(\prod_i [X^h]p_i\right) W
          +\sum_{j=1}^N\left(\prod_i p_i(u_j)\right)V_j .
\end{equation}
Here $[X^h]$ denotes coefficient extraction.
If $[K:F]=d$, $K/F$ has a power basis and $F$ contains $n(d-1)$ distinct
elements, multiplication of $n$ inputs admits a formula of length
$1+n(d-1)$. In particular, for $\#F=q$ and $\lambda\ne0$,
\[
                 n(d-1)\le q
            \quad\Longrightarrow\quad R_{n+1}=1+n(d-1).
\]
\end{proposition}

\begin{proof}
The product $P=\prod_i p_i$ has degree at most $N$. The only way
to reach exponent $N$ is to take degree $h$ from every factor,
so $B=[X^N]P=\prod_i [X^h]p_i$. For $N>0$, write
$I((y_j)_j)=\sum_j y_j V_j$ for Lagrange interpolation at the $u_j$.
Since $\deg(P-BX^N)<N$, we have
$P-BX^N=I((P(u_j)-Bu_j^N)_j)$. Taking
$W=X^N-I((u_j^N)_j)$ gives~\eqref{eq:generalnodes} by linearity.
For $N=0$ take $W=1$, since $P=B$.

Given a basis $1,z,\ldots,z^{d-1}$, represent each input $x_i$ by
its coordinate polynomial $p_i$ with $p_i(z)=x_i$. The map
$x_i\mapsto p_i$ is linear. Take $h=d-1$ and evaluate
\eqref{eq:generalnodes} at $z$. The coefficient and evaluation maps
are linear in each input, and the fixed output vectors are $W(z)$
and the $V_j(z)$. Over a finite field the primitive element theorem
provides a power basis. The node condition then gives the upper
bound by Proposition~\ref{prop:output}, and Theorem~\ref{thm:growth}
gives equality.
\end{proof}

\section{Recovering a projective line from the outputs}\label{sec:data}

Fix $d=[K:F]\ge2$, $n\ge2$ and $s=1+n(d-1)$ through
Theorem~\ref{thm:classes}. We start with an arbitrary formula of
this length. In particular, the input forms need satisfy no
symmetry condition. Write $G=K^\times/F^\times$ and $[u]$ for the
direction of $u\in K^\times$.

\begin{definition}[Formulas and equivalence]\label{def:formulas}
A formula is the data $(v_j,\ell_{ij})$ of~\eqref{eq:output},
including the requirement that the identity hold on all inputs.
Two formulas are equivalent if there is a row permutation $\sigma$
and there are $c_{ij}\in F^\times$ such that
\[
  \ell'_{ij}=c_{ij}\ell_{i,\sigma(j)},\qquad
   \left(\prod_i c_{ij}\right)v'_j=v_{\sigma(j)}
   \quad\text{for every }j .
\]
We keep the input labels fixed.
\end{definition}

\begin{definition}[Generating lines]\label{def:line}
For a two-dimensional $F$-subspace $W\subseteq K$ write
$\mathbb P(W)=\{[u]:0\ne u\in W\}\subseteq G$.
Call this a \emph{generating line} if $F(f/e)=K$ for every
ordered basis $e,f$ of $W$.
\end{definition}

\begin{lemma}\label{lem:span}
Two distinct directions determine a unique projective line.
For the generating condition it suffices to check one basis.
\end{lemma}
\begin{proof}
Representatives of distinct directions are independent, so their
span is the unique plane containing both. Given a basis $e,f$ of
a plane, every $u$ in it satisfies $u/e\in F(f/e)$. Thus for a
second basis $e',f'$ the ratio $f'/e'=(f'/e)/(e'/e)$ belongs to
$F(f/e)$. Interchanging the bases gives equality of the two fields.
\end{proof}

\paragraph{How to leave one row.}
A nonzero value at input $i$ can annihilate any prescribed $d-1$
rows in its column. With $n$ inputs we can thus remove $s-1$ rows.
It is useful to keep $d$ rows available until the last substitution.

\begin{lemma}[Isolating a row]\label{lem:isolate}
On any input $i$, every set $S$ of $d-1$ rows has a nonzero
common kernel vector. Its vanishing set in that column is exactly
$S$, and it is unique up to $F^\times$. Any $d$ rows have zero
common kernel. All $v_j$ are nonzero.
\end{lemma}
\begin{proof}
Existence follows from dimension. If a nonzero input annihilated
$d$ rows, partition the remaining $(n-1)(d-1)$ rows into blocks
of $d-1$, one per remaining input. Using nonzero vectors that
annihilate the assigned blocks would give zero for a product of
nonzero elements. Thus no additional row vanishes. On the common
kernel for $S$, any further row is injective, giving uniqueness
of the direction. Finally partition all rows except $j$ into
$n$ blocks of $d-1$. Only row $j$ survives, so the nonzero product
is an $F^\times$-multiple of $v_j$.
\end{proof}

Denote the unique direction for input $i$ and set $S$ by $X_i(S)$.
Put $u_j=v_j^{-1}$ and $b_j=[u_j]$.

\begin{lemma}[Exchange]\label{lem:exchange}
For any set $T$ of $d$ rows the direction
\[
                  X_i(T\setminus\{j\})b_j
\]
is independent of $j\in T$.
\end{lemma}
\begin{proof}
On the other $n-1$ inputs choose fixed nonzero values annihilating
the complement of $T$, one block per input. Write $a$ for their
product. If $[x]=X_i(T\setminus\{j\})$, then only row $j$ survives
and $[ax]=[v_j]$. Hence the displayed direction is $[a]^{-1}$.
\end{proof}

Figure~\ref{fig:exchange} illustrates the key point. Changing the
surviving row inside $T$ leaves every other input fixed.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=0.76cm,y=0.68cm,font=\small]
\foreach \i in {1,...,7} {
  \node at (\i,2.55) {$\i$};
  \node at (\i+10,2.55) {$\i$};
}
\foreach \p in {0,10} {
  \begin{scope}[xshift=\p*0.76cm]
  \draw[rounded corners=2pt] (0.55,0.75) rectangle (3.45,2.94);
  \draw (3.6,.75) rectangle (5.48,2.94);
  \draw (5.52,.75) rectangle (7.4,2.94);
  \node at (2,3.36) {$T$};
  \node at (4.55,3.36) {$x_2$};
  \node at (6.48,3.36) {$x_3$};
  \foreach \i in {4,5,6,7} {\node at (\i,1.45) {$\times$};}
  \node at (3,1.45) {$\times$};
  \end{scope}
}
\draw[->,thick] (7.75,1.82)--(10.15,1.82);
\node[above,font=\footnotesize] at (8.95,1.90) {change $x_1$};
\foreach \i in {1,12} {\node[draw,circle,thick,ink,inner sep=1.5pt] at (\i,1.45) {$*$};}
\foreach \i in {2,11} {\node at (\i,1.45) {$\times$};}
\node at (4,0) {$[x_1]=X_1(\{2,3\})$};
\node at (14,0) {$[x_1]=X_1(\{1,3\})$};
\end{tikzpicture}
\caption{Exchange for $n=d=3$. The numbers index rows.
The fixed inputs $x_2,x_3$ kill rows $4,5$ and $6,7$ respectively.
Crosses mark zero terms and a circle marks the surviving term.
Both $X_1(\{2,3\})b_1$ and $X_1(\{1,3\})b_2$ equal $[x_2x_3]^{-1}$.}
\label{fig:exchange}
\end{figure}

\begin{theorem}[Input directions and normalization]\label{thm:extract}
There are shifts $g_1,\ldots,g_n\in G$ satisfying
\begin{equation}\label{eq:match}
           X_i(S)=g_i\prod_{j\in S} b_j
                  \qquad(\#S=d-1).
\end{equation}
For \emph{any} directions $b_j$ and shifts $g_i$ satisfying
\eqref{eq:match},
\begin{equation}\label{eq:normal}
 [v_j]=\left(\prod_i g_i\right)\prod_{k\ne j} b_k,\qquad
 \bigl(\forall j,\ b_j=[v_j^{-1}]\bigr)\ \Longleftrightarrow\
 \left(\prod_i g_i\right)\prod_k b_k=1 .
\end{equation}
\end{theorem}
\begin{proof}
First take $b_j=[v_j^{-1}]$. Divide the expression in
Lemma~\ref{lem:exchange} by $\prod_{k\in T}b_k$. This shows that
$X_i(S)/\prod_{k\in S}b_k$ is unchanged when we replace one row
of $S$ by another. Such exchanges connect all $(d-1)$-subsets,
since each replacement can increase the intersection with a target
subset. The common value is $g_i$.

For arbitrary data satisfying~\eqref{eq:match}, partition the rows
other than $j$ into $n$ blocks $S_i$ of size $d-1$. The isolating
substitution of Lemma~\ref{lem:isolate} gives
$[v_j]=\prod_i X_i(S_i)$. This yields the first identity
in~\eqref{eq:normal}. Multiplying by $b_j$ proves the second.
\end{proof}

\begin{theorem}[The line of reciprocal outputs]\label{thm:plane}
If~\eqref{eq:match} holds with $b_j=[u_j]$ for $u_j\ne0$, the
$b_j$ are distinct and lie on a generating line. In particular,
this holds for the reciprocals of the output vectors.
\end{theorem}
\begin{proof}
Fix an input $i$. For distinct rows $a,b$ and any row $j$, choose
$d-2$ rows $H$ avoiding $a,b,j$. This is possible since
$s\ge d+1$. Take $c\in K^\times$ representing $g_i\prod_{k\in H}b_k$.
For $k\notin H$ the vector $cu_k$ vanishes in column $i$ exactly on
$H\cup\{k\}$. In particular $cu_a$ and $cu_b$ have distinct
directions. Both lie in the common kernel for $H$, which has
dimension at most two since evaluation on rows $a,b$ is injective
there. Thus $cu_j$ lies in their span. Cancelling $c$ puts every
$u_j$ in the same plane $W=\langle u_a,u_b\rangle_F$.

To see why this plane generates the whole extension, we turn the
products in~\eqref{eq:match} into a basis of $K$ by isolating one
row at a time among $d$ rows. Choose a basis
$e,f$ of $W$, let $M=F(f/e)$ and choose $c_i$ representing $g_i$.
For a fixed set $T$ of $d$ rows use the vectors
\[
                     z_a=c_i\prod_{k\in T\setminus\{a\}}u_k
                            \qquad(a\in T).
\]
The evaluation matrix on $T$ is diagonal with nonzero diagonal
by~\eqref{eq:match}. In particular, for every $x\in K$,
\begin{equation}\label{eq:expansion}
             x=\sum_{a\in T}
                 \frac{\ell_{ia}(x)}{\ell_{ia}(z_a)}z_a .
\end{equation}
Indeed the difference vanishes on all $d$ rows.
Each $u_k/e$ lies in $M$, so all $z_a/(c_i e^{d-1})$ do too.
Dividing~\eqref{eq:expansion} by the same nonzero scalar gives
$K=M$.
\end{proof}

\section{Interpolation and the classification}\label{sec:reconstruction}

We now reverse the argument. The data in~\eqref{eq:match} specify
the kernels of groups of forms. Our task is to obtain an identity
for all inputs with precisely these kernels. The point at infinity
must be handled even when all $q+1$ points of a finite line occur.
We choose the evaluation functional for the direction $[a:b']$
so that it kills $a+b'X$. A product omitting a single linear
factor then isolates precisely the corresponding evaluation.

\begin{lemma}[Interpolation at prescribed directions]\label{lem:chart}
Let $s>0$ and $a_j,b'_j\in F$ for $1\le j\le s$.
On polynomials of degree at most $m$ put
\[
 E_j^m(P)=
 \begin{cases}
  P(-a_j/b'_j),& b'_j\ne0,\\
  [X^m]P,& b'_j=0 .
 \end{cases}
\]
For a finite family with $\deg P_i\le m_i$, the product has degree
at most $M=\sum_i m_i$ and $E_j^M(\prod_i P_i)=\prod_i E_j^{m_i}(P_i)$.
Suppose $\deg L_k\le1$ and $E_j^1(L_k)=0$ exactly when $j=k$.
For $Q_j=\prod_{k\ne j} L_k$ and $\deg P\le s-1$ one has
\[
                P=\sum_j\frac{E_j^{s-1}(P)}{E_j^{s-1}(Q_j)}Q_j .
\]
\end{lemma}
\begin{proof}
Since $\deg P_i\le m_i$, the coefficient of $X^M$ in the product
can only be $\prod_i [X^{m_i}]P_i$. This proves
the product rule at infinity. At a finite point it is immediate.
Thus $E_j^{s-1}(Q_k)\ne0$ exactly when $j=k$. The $Q_k$ form a basis
by dimension, and evaluation gives the coefficients.
\end{proof}

\begin{theorem}[Reconstruction]\label{thm:reconstruct}
Given $s$ distinct directions $b_j$ on a generating line
$\mathbb P(W)$ and arbitrary $g_1,\ldots,g_n\in G$, there is a
formula of length $s$ satisfying~\eqref{eq:match}.
\end{theorem}
\begin{proof}
Choose a basis $e,f$ of $W$ and put $\theta=f/e$.
Write $u_j=a_j e+b'_j f$ for representatives of $b_j$ and set
$L_j=a_j+b'_jX$, so $u_j=eL_j(\theta)$. The coefficient pairs
are nonzero and pairwise nonproportional. Thus $E_j^1(L_k)=0$
exactly when $j=k$, including the case $b'_j=0$ where $E_j^1(L_k)=b'_k$.
Take $c_i$ representing $g_i$ and set $r_i=c_i e^{d-1}$.
Since $F(\theta)=K$, evaluation at $\theta$ identifies the
polynomials of degree less than $d$ with $K$ as $F$-vector spaces.
Thus $x_i=r_iP_i(\theta)$ determines $P_i$ of degree at most $d-1$
linearly in $x_i$. Put
\begin{equation}\label{eq:rebuild}
      \ell_{ij}(x_i)=E_j^{d-1}(P_i),\qquad
      v_j=\frac{(\prod_i r_i)Q_j(\theta)}{E_j^{s-1}(Q_j)} .
\end{equation}
Apply Lemma~\ref{lem:chart} to $\prod_i P_i$, of degree at most
$n(d-1)=s-1$, evaluate at $\theta$ and multiply by $\prod_i r_i$.
The product rule for the $E_j$ gives~\eqref{eq:output}.

For $\#S=d-1$ choose $P_i=\prod_{k\in S}L_k$. Its evaluations vanish
on $S$, and the corresponding input is $c_i\prod_{k\in S}u_k$.
Lemma~\ref{lem:isolate} now proves~\eqref{eq:match} for every $S$.
\end{proof}

\begin{lemma}[Uniqueness with the rows fixed]\label{lem:formunique}
Two formulas satisfying~\eqref{eq:match} for the same data
are equivalent with the identity permutation.
\end{lemma}
\begin{proof}
For any $i,j$, take $d$ rows $T$ containing $j$. Choose inputs
$z_a$ in the common directions $X_i(T\setminus\{a\})$, $a\in T$.
On this basis both forms in position $(j,i)$ vanish except at $z_j$,
where they are nonzero. Formula~\eqref{eq:expansion} gives
$\ell'_{ij}=c_{ij}\ell_{ij}$ for $c_{ij}\in F^\times$.
Isolate row $j$ as in Lemma~\ref{lem:isolate}. Comparing the two
values of the product gives $(\prod_i c_{ij})v'_j=v_j$.
\end{proof}

\begin{theorem}[Classification at the linear bound]\label{thm:classes}
Let $[K:F]=d\ge2$, $n\ge2$ and $s=1+n(d-1)$. The equivalence
classes of formulas of length $s$ are in bijection with the triples
\[
       \bigl(W,\ B,\ (g_2,\ldots,g_n)\bigr)
\]
where $\mathbb P(W)$ is a generating line, $B$ is an $s$-element
subset of $\mathbb P(W)$ and $(g_2,\ldots,g_n)\in G^{n-1}$.
Here $B$ is the set of reciprocal output directions, and $g_1$
is determined by~\eqref{eq:normal}.
\end{theorem}
\begin{proof}
Theorems~\ref{thm:extract} and~\ref{thm:plane} give such data from
any formula. The line is determined by two points. Each shift is
recovered using any one set $S$ in~\eqref{eq:match}. A term
permutation only reorders the reciprocal directions and transports
the sets $S$ by the same permutation. Rescaling as in
Definition~\ref{def:formulas} preserves the corresponding
directions and kernels. Thus the triple is well defined.

Conversely enumerate $B$, solve~\eqref{eq:normal} for $g_1$ and
apply Theorem~\ref{thm:reconstruct}. The normalization guarantees
that the prescribed points are exactly the reciprocal directions.
For any two formulas giving the same triple, align the rows using
these distinct directions. The normalization fixes the same $g_1$
in both, so Lemma~\ref{lem:formunique} gives equivalence.
\end{proof}

\begin{corollary}[Pairing preserves the quotient]\label{cor:dualclasses}
For every finite extension $K/F$, nonzero $\lambda$ and $n,s\ge0$,
pairing the output gives a bijection from the formula classes of
Definition~\ref{def:formulas} to the length-$s$ decompositions of
$Z_{n+1,\lambda}$ modulo row permutations and rescaling all $n+1$
factors over $F^\times$ with product one in each row. Thus for
$n,d\ge2$ and $s=1+n(d-1)$ these scalar classes have the same
parameters as in Theorem~\ref{thm:classes}.
\end{corollary}
\begin{proof}
The conversions in Proposition~\ref{prop:output} are inverse on
ordered formulas, since $\Phi_\lambda$ is a linear isomorphism.
For each row $j$, an input rescaling by $c_{ij}$ requires the
output to be multiplied by $(\prod_i c_{ij})^{-1}$. By linearity
this multiplies its paired form by exactly the same scalar.
Conversely the product-one condition forces that scalar on the
paired form and hence on the output vector. Both conversions
commute with row permutations.
\end{proof}

\section{The threshold and the number of classes}\label{sec:count}

\begin{theorem}[Attaining the linear bound over an arbitrary field]\label{thm:simple}
Let $K/F$ have finite degree $d$ and let $n\ge2$. A formula
of length $1+n(d-1)$ exists if and only if $K/F$ is simple and
$F$ contains at least $n(d-1)$ distinct elements. Equivalently,
these conditions characterize $R_{n+1}=1+n(d-1)$ for $\lambda\ne0$.
For $\#F=q$ they reduce to $n(d-1)\le q$.
\end{theorem}
\begin{proof}
For $d=1$ simplicity is automatic and Theorem~\ref{thm:growth} applies.
Otherwise Theorem~\ref{thm:plane} gives a generator. On its line send
one point to $[1:0]$. The other $n(d-1)$ have distinct coordinates
$[a:1]$, giving evaluation at $-a$ in Lemma~\ref{lem:chart}.
Conversely, given a power basis, interpolate at $n(d-1)$ finite
nodes and infinity as in Proposition~\ref{prop:generalnodes}.
The rank assertion follows from Proposition~\ref{prop:output} and
Theorem~\ref{thm:growth}. Finite fields admit a primitive element.
\end{proof}

The field-size obstruction is already visible in the plane argument.
Determining the classes requires the extra step of distinguishing
all possible planes in the fixed space $K$.

\begin{lemma}[Counting generating lines]\label{lem:countlines}
Suppose $\#F=q$ and $d\ge2$. Write
\[
             D_d(q)=\sum_{r\mid d}\mu(d/r)q^r ,
\]
where $\mu$ is the M\"obius function. There are $D_d(q)$ elements
$\theta\in K$ with $F(\theta)=K$. The number of generating lines
is
\[
               \frac{(q^d-1)D_d(q)}{(q^2-1)(q^2-q)} .
\]
Each contains $q+1$ directions.
\end{lemma}
\begin{proof}
For every divisor $r$ of $d$ there is a unique intermediate field
of degree $r$, and it contains $x$ precisely when $[F(x):F]\mid r$.
Indeed the Galois group is cyclic of order $d$, and the subgroup
of index $r$ is generated by the $r$th power of a generator.
Inclusion of these subgroups corresponds to reverse divisibility
of indices. Thus $q^r$ counts exactly the elements whose degrees
divide $r$. M\"obius inversion gives the asserted count of generators.

By Lemma~\ref{lem:span} the ordered bases of all the generating
planes are precisely the pairs $(e,e\theta)$ for $e\ne0$ and
$F(\theta)=K$. Each plane has $q^2-1$ choices for its first vector
and $q^2-q$ for its second. Dividing gives the number of planes.
Grouping the $q^2-1$ nonzero vectors of each plane into directions
of size $q-1$ gives the last assertion.
\end{proof}

\begin{theorem}[Number of formula classes]\label{thm:count}
For $\#F=q$, $d,n\ge2$ and $s=1+n(d-1)$ the number of
equivalence classes of length-$s$ formulas is
\begin{equation}\label{eq:count}
  \frac{(q^d-1)D_d(q)}{(q^2-1)(q^2-q)}
  \binom{q+1}{s}
  \left(\frac{q^d-1}{q-1}\right)^{n-1}.
\end{equation}
In degree two this is $\binom{q+1}{n+1}(q+1)^{n-1}$.
\end{theorem}
\begin{proof}
Choose a generating line as in Lemma~\ref{lem:countlines} and
an unordered set of $s$ points on it. Each free shift has
$\#G=(q^d-1)/(q-1)$ choices. Apply Theorem~\ref{thm:classes}.
For prime $d$ we have $D_d(q)=q^d-q$, giving the stated
simplification at $d=2$.
\end{proof}

\begin{example}[Three inputs of degree three]\label{ex:cubic}
Over the field of order seven, $s=7$ and $D_3(7)=336$.
There are $57$ generating lines and $57$ choices for each of
two free shifts. Omitting one of the eight points on the line
gives the required seven points. Thus there are
$57\cdot8\cdot57^2=1\,481\,544$ classes.
\end{example}

When $s>q+1$, the binomial coefficient is zero. This says nothing
about the number of formulas of the true minimum length. We now
determine that length at the first such input count in degree two.

\section{A quadratic estimate by counting directions}\label{sec:quadratic}

In degree two the linear bound is $s=t=n+1$. We specialize
Proposition~\ref{prop:generalnodes} to $h=1$ with $n$ distinct nodes
in $F$ and give the formula in any $F$-basis of $K$. This includes
$n=0,1$, outside the range of Theorem~\ref{thm:simple}. A one-column count will
then control rank growth even after interpolation fails. For a basis $1,z$ the grid construction
of~\cite[\S5.3, Lemma~10]{BMS} requires at least $n+1$ elements
of $F$. Using infinity allows us to include the case $n=q$.

For the value at infinity in homogeneous polynomial testing, see
Bshouty~\cite[Lemma~7(1)]{B12}. For input-symmetric multiplication
and its connection to testers, see~\cite[Theorems~2(1) and~5]{B13}.
We allow a different linear form on each input of a term.

\begin{lemma}[Interpolation with a value at infinity]\label{lem:interp}
For distinct $u_1,\ldots,u_n\in F$
there exist $W,V_1,\ldots,V_n\in F[X]$ depending only on the nodes
such that for all $a_i,b_i\in F$,
\begin{equation}\label{eq:interpolate}
 \prod_{i=1}^n(a_i+b_i X)
 = \left(\prod_i b_i\right)W
   +\sum_{j=1}^n \left(\prod_i(a_i+b_i u_j)\right)V_j .
\end{equation}
\end{lemma}
\begin{proof}
Take $h=1$ in Proposition~\ref{prop:generalnodes}. The coefficient
at infinity for $a_i+b_i X$ is $b_i$, even if it vanishes.
\end{proof}

\begin{proposition}\label{prop:nodes}
If $[K:F]=2$ and $F$ contains $n$ distinct elements, the product of
$n$ inputs in $K$ admits a decomposition of length $n+1$.
For $\lambda\ne0$ we have $R_{n+1}=n+1$.
\end{proposition}

\begin{proof}
For a basis $e_0,e_1$ put $z=e_1/e_0$.
Writing $x_i=a_i e_0+b_i e_1=e_0(a_i+b_i z)$ gives
\[
   \prod_i x_i=e_0^n P(z),\qquad P(X)=\prod_i(a_i+b_i X).
\]
In~\eqref{eq:interpolate}, both $b_i$ and $a_i+b_i u_j$ are linear
forms in $x_i$. The output vectors are $e_0^n W(z)$ and
$e_0^n V_j(z)$, independent of the inputs. This gives~\eqref{eq:output}
with $n+1$ terms. Proposition~\ref{prop:output} gives the upper bound
and Theorem~\ref{thm:growth} gives the reverse inequality.
\end{proof}

\begin{corollary}\label{cor:infinite}
For a quadratic extension of an infinite field and $\lambda\ne0$,
$R_{n+1}=n+1$ for every $n\ge0$.
\end{corollary}
\begin{proof}
For every $n$ there are $n$ distinct elements to use in
Proposition~\ref{prop:nodes}.
\end{proof}

In degree two the Griesmer bound has a short counting proof.
It rules out length $n+1$ for $n>q$ and also gives the growth
estimate in Section~\ref{sec:bounds}. We apply~\eqref{eq:support}
to all nonzero $a$ at once. Summand $j$, a row in
Figure~\ref{fig:contraction}, becomes column $j$ in Figure~\ref{fig:count}.

\begin{lemma}[Counting contractions]\label{lem:count}
Let $r,s$ be nonnegative integers, $\#F=q$ and $[K:F]=2$.
Suppose $\alpha_1,\ldots,\alpha_s\in K^\vee$ satisfy
$\#\{j:\alpha_j(a)\ne0\}\ge r$ for every $a\in K^\times$.
Then $(q+1)r\le qs$. In particular, for $\lambda\ne0$ and $t\ge1$,
\[
                 (q+1)R_t\le qR_{t+1}.
\]
\end{lemma}

\begin{proof}
Mark the entries $(a,j)$ for which $\alpha_j(a)\ne0$ in a table with
rows indexed by $K^\times$ and columns indexed by $1,\ldots,s$.
Every row contains at least $r$ marks. Each kernel has dimension at
least one, hence contains at least $q$ vectors, including zero.
Only vectors outside the kernel give marks, so each column contains
at most $q^2-q$ marks. Counting both ways gives
\[
             (q^2-1)r\le(q^2-q)s .
\]
Cancel $q-1>0$. For the rank bound, take the first factors of a shortest
decomposition of $Z_{t+1,\lambda}$. Its length is $s=R_{t+1}$,
and~\eqref{eq:support} allows us to take $r=R_t$.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>=stealth]
  \draw[thin] (0,0) rectangle (6,1.18);
  \draw[ink,thick] (0,0.31) rectangle (6,0.87);
  \draw[ink,thick,dashed] (1.72,0) rectangle (4.28,1.18);
  \node at (3,1.46) {$j\in\{1,\ldots,s\}$};
  \node[anchor=east] at (-0.08,0.59) {$a\in K^\times$};
  \node at (3,0.59) {$\alpha_j(a)\ne0$};
  \draw[->,thick] (6.15,0.59) -- (6.85,0.59);
  \node[anchor=west] at (6.88,0.59) {$\ge r$ marks};
  \draw[->,thick] (3,-0.08) -- (3,-0.48);
  \node[anchor=west] at (3.08,-0.32) {$\le q^2-q$ marks};
\end{tikzpicture}
\caption{Schematic count for $s\ge1$ in Lemma~\ref{lem:count}.
Mark $(a,j)$ when $\alpha_j(a)\ne0$. Read across row $a$ for a
fixed substitution and down column $j$ for a fixed linear form.}
\label{fig:count}
\end{figure}

\begin{theorem}[The quadratic threshold]\label{thm:threshold}
Let $K/F$ be quadratic with $\#F=q$ and let $\lambda\ne 0$. For every
$t\ge 1$,
\[
   R_t=t\quad\Longleftrightarrow\quad t\le q+1.
\]
For $q+1$ inputs, corresponding to $t=q+2$,
\[
                   q+3\le R_{q+2}\le 2(q+1).
\]
\end{theorem}

\begin{proof}
Set $t=n+1$. For $n\le q$ use Proposition~\ref{prop:nodes}.
For $n>q$, apply Lemma~\ref{lem:count} once to the lower bound
$R_n\ge n$ from Theorem~\ref{thm:growth} to obtain
\[
     q R_{n+1}\ge(q+1)R_n\ge(q+1)n>q(n+1).
\]
Thus $R_{n+1}>n+1$. At $n=q+1$ integrality gives the stated lower
bound. The upper bound follows from $R_{q+1}=q+1$ and
Corollary~\ref{cor:upper}.
\end{proof}

\begin{corollary}\label{cor:mult}
For a quadratic extension of a field with $q$ elements, every
decomposition~\eqref{eq:output} of the product of $n$ inputs has
at least $n+1$ terms. A decomposition of length $n+1$ exists
if and only if $n\le q$.
\end{corollary}

\begin{proof}
Take the first coordinate functional of a basis of $K/F$. It is
nonzero since it takes value $1$ on the first basis vector.
By Proposition~\ref{prop:output} and the observation after
Definition~\ref{def:rank}, a length $s$ is available exactly when
$R_{n+1}\le s$. Theorem~\ref{thm:growth} gives
$R_{n+1}\ge n+1$, and Theorem~\ref{thm:threshold} characterizes equality.
\end{proof}

In the rest of the quadratic argument we fix $\lambda\ne0$.
We will use the following description of linear forms.

\begin{lemma}[Directions]\label{lem:rays}
Let $[K:F]=2$. Write $[x]\in G=K^\times/F^\times$ for the class of
$x\in K^\times$. Every nonzero form $f\in K^\vee$ determines a unique
$\kappa(f)\in G$ such that
\[
             f(x)=0\quad\Longleftrightarrow\quad [x]=\kappa(f)
             \qquad(x\in K^\times).
\]
Two nonzero forms have the same kernel direction precisely when
they are proportional over $F$. Two forms agreeing on representatives
of two distinct directions agree everywhere. If $\#F=q$, then $\#G=q+1$.
\end{lemma}

\begin{proof}
The kernel of a nonzero form has dimension one. Thus its nonzero
vectors form one coset of $F^\times$ in $K^\times$. A nonzero
difference of forms can vanish on only one direction, proving the
assertion on agreement. If $f,g$ share a kernel, choose $x$ with
$f(x)=1$. Then $g(x)\ne0$ and $g$ agrees with $g(x)f$ on $x$ and
on the kernel. The converse is immediate. Finally, when $F$ is
finite, each coset has $q-1$ elements out of the $q^2-1$ elements
of $K^\times$.
\end{proof}

At $t=q+1$ over a field of order $q$, a column of a shortest
decomposition must use every direction. We will use this fact on the two parts of a shortest formula
at doubling. There is also a constraint across columns, which we
record for the scalar classification in the supplement.

\begin{lemma}[Transversals]\label{lem:transversal}
Suppose $[K:F]=2$, $\lambda\ne0$, $t\ge2$ and~\eqref{eq:decomp}
has $s=t$ rows. Write $c=\kappa(\lambda)$. All factors are nonzero.
The array $D_{ji}=\kappa(\ell_{ij})$
has distinct entries in each column, and
\begin{equation}\label{eq:transversal}
              \prod_{i=1}^t D_{\sigma(i),i}=c
              \qquad\text{for every permutation }\sigma\in S_t .
\end{equation}
\end{lemma}

\begin{proof}
For any fixed axis $i$ and $a\ne0$, at most one row $j$ satisfies
$\ell_{ij}(a)=0$. Indeed, move that axis to the first position by permuting
the arguments and the corresponding factors. The product is unchanged,
and Lemma~\ref{rem:support} leaves at least $R_{t-1}\ge t-1$ rows.
If one factor were zero, a nonzero kernel vector for any other factor
in its column would annihilate both rows. The same argument excludes
two equal directions in a column.

Now choose $x_i$ representing $D_{\sigma(i),i}$ for each $i$.
In every row at least one factor evaluates to zero, so
$\lambda(\prod_i x_i)=0$.
The product is nonzero and its direction is $c$ by Lemma~\ref{lem:rays}.
\end{proof}

\section{Partial products from a shortest decomposition}\label{sec:endpoints}

For the quadratic extension of a field of order $q$ we have seen
what one column can tell us. To study several columns at once we
will encode each axis by a vector over $K$, one entry per row.
We need two features of the encoding. Equal entries must detect
equal kernels, and products of entries must describe how the terms
of a decomposition cancel.

Consider a decomposition of~\eqref{eq:form} of length $s$.
When $s>t$, a substitution may annihilate several rows at once.
We will measure how many distinct rows we can eliminate by
choosing one direction on each of several axes.

Label entry $(j,i)$ by $D_{ji}=\kappa(\ell_{ij})$, using one fixed
direction for every occurrence of the zero form. A choice of labels
on some axes \emph{covers} a row if at least one chosen label matches
the entry of that row on its axis.

\begin{lemma}[Simultaneous substitutions]\label{lem:cover}
Let $[K:F]=2$ and $\lambda\ne0$. If labels on $k<t$ axes
cover all rows in $S$, then
\begin{equation}\label{eq:cover}
                        \#S+t\le s+k .
\end{equation}
\end{lemma}

\begin{proof}
If the inequality failed, the number $s-\#S$ of remaining rows
would be smaller than the number $t-k$ of unused axes.
Assign a different unused axis to each remaining row, and choose
the label of that row there. We can still leave one axis free.
On each other axis substitute a nonzero representative of the
chosen direction, using any nonzero value on unassigned axes.
Every summand vanishes. The product of the fixed values is nonzero,
so the free variable can make the full product any $y\in K$.
Taking $\lambda(y)\ne0$ gives a contradiction.
\end{proof}
\begin{lemma}\label{lem:nonzero}
In finite degree, every factor of a shortest decomposition of
positive length on a positive number of axes is nonzero.
\end{lemma}
\begin{proof}
A zero factor would make its entire row zero. Deleting this row
would give a shorter decomposition.
\end{proof}

\paragraph{Two coefficients per variable.}
Let $\#F=q$. We continue to measure rank over $F$. For the dimension
argument we view the values of the forms in $K$ and take spans over
$K$. The two coefficients below will let us separate the contributions
of the variables.

\begin{lemma}[Frobenius coordinates]\label{lem:frobenius}
Let $[K:F]=2$ and $\#F=q$. Every $F$-linear map $K\to K$
has a unique expression $x\mapsto a x+b x^q$ with $a,b\in K$.
Every nonzero $\ell\in K^\vee$, viewed as taking values in $K$,
can be written
\[
 \ell(x)=a x+a^q x^q=a(x+z x^q),\qquad a\in K^\times,\quad z=a^q/a.
\]
Two such forms have the same $z$ if and only if their kernels agree.
Kernel directions $[u]$ are in bijection with their coordinates $z$ via
\[
      K^\times/F^\times \longrightarrow
        U=\{z\in K^\times:z z^q=1\},\qquad [u]\longmapsto -u/u^q,
\]
where $U$ is the norm-one subgroup of order $q+1$.
\end{lemma}

\begin{proof}
The $q$-power Frobenius on $K$ has order two. A relation
$a x+b x^q=0$ for all $x$ gives $a=-b$ at $1$. If $b\ne0$, this
would make Frobenius the identity. Thus the two maps are independent
over $K$, and $\operatorname{Hom}_F(K,K)$ has dimension two over $K$.

The trace $K\to F$ is nonzero. By Corollary~\ref{cor:multiplier}
we have $\ell(x)=\operatorname{Tr}_{K/F}(ax)$ for some $a\ne0$.
The finite-field trace formula gives the displayed expression.
If $x\ne0$ lies in the kernel, then $z x^q=-x$. Thus the kernel
determines $z$, and the same equation recovers the kernel from $z$.

Write $\sigma(x)=x^q$. The norm is $x\sigma(x)$ and maps $K^\times$
onto $F^\times$, so its kernel has order $(q^2-1)/(q-1)=q+1$.
Since $\sigma^2$ is the identity and $\sigma$ fixes $F$, the ratio
$-u/\sigma(u)$ has norm one and depends only on $[u]$.
To recover a direction for $z\in U$, we seek $u$ with
$z\sigma(u)=-u$. For any $y$, the difference
$u=y-z\sigma(y)$ satisfies this equation since $z\sigma(z)=1$.
Independence of the two maps lets us choose $y$ with $u\ne0$.
Thus the map is onto, and Lemma~\ref{lem:rays} gives equal sizes.
\end{proof}

To see why we multiply these coordinates, expand a row of the
decomposition after extracting the first coefficient of each form.
Choosing the Frobenius term on precisely the axes of $J$ leaves
the product of their labels as its coefficient. The target form
uses only the empty and full choices, so all intermediate
coefficients must cancel in the sum.

Write $T=\{1,\ldots,t\}$. For vectors $z_i\in K^N$ put
$z_J=\prod_{i\in J}z_i$, using coordinatewise multiplication and
$z_\varnothing=\mathbf1$. Write $z_i(j)$ for entry $j$ of $z_i$,
and write $w\cdot v=\sum_j w_jv_j$ without conjugation.

\begin{lemma}[Endpoint coefficients]\label{lem:moments}
Suppose $a\in K$, $w\in K^N$ and the vectors $z_i$ satisfy
\[
 a\prod_i x_i+a^q\prod_i x_i^q
       =\sum_j w_j\prod_i\bigl(x_i+z_i(j)x_i^q\bigr)
                         \qquad(x_i\in K).
\]
Then for each $J\subseteq T$,
\[
 w\cdot z_J = a\,\mathbf1_{J=\varnothing}+a^q\,\mathbf1_{J=T},
\]
where the indicators are scalars. Also, for any nonzero $c_i\in K$,
\[
  \left(\prod_i c_i\right)\prod_i(c_i^q/c_i)
       =\left(\prod_i c_i\right)^q .
\]
\end{lemma}
\begin{proof}
We can replace each $x_i^q$ by an independent variable $y_i$.
Indeed, fix the remaining variables. Both sides have the form
$A x_i+B x_i^q$ with the same two coefficients by
Lemma~\ref{lem:frobenius}. Hence the identity holds with $A x_i+B y_i$
on that axis. Repeat on each axis. Now take $(x_i,y_i)=(0,1)$
for $i\in J$ and $(1,0)$ otherwise. The last formula follows
by cancellation factor by factor.
\end{proof}

The weighted sums vanish away from the endpoints.
We record what else we need to use this observation over any field.

\begin{definition}\label{def:partial}
Over any field $K$, call $(z,w)$ \emph{endpoint data} if all
$z_i(j)$ and $w_j$ are nonzero and the following hold.
\begin{enumerate}
\item $w\cdot\mathbf1$ and $w\cdot z_T$ are nonzero, and
$w\cdot z_J=0$ for $\varnothing\ne J\subsetneq T$.
\item For any set $S$ of rows, $\sum_{j\in S}w_j=0$ implies
$\sum_{j\in S}w_j z_T(j)=0$.
\item If $v\in K^N$ satisfies $v\cdot z_J=0$ for all $J\subseteq T$,
then $v=0$.
\end{enumerate}
For any $z$ and $I\subseteq T$ define three spaces over $K$,
\[
 \begin{aligned}
 V_I&=\langle z_J:J\subseteq I\rangle, & h(I)&=\dim_K V_I,\\
 A_I&=\langle z_J:J\subsetneq I\rangle, &
 B_I&=\langle z_J:\varnothing\ne J\subseteq I\rangle .
 \end{aligned}
\]
Thus $A_I$ omits the full product and $B_I$ omits the empty one.
Write $i\sim k$ if $z_i=c z_k$ for some $c\in K^\times$.
\end{definition}

Randriambololona~\cite[Proposition~5.5]{Rand} shortens an algorithm
to the dimension of the product of its evaluation codes. Here we
need spanning over $K$ for the normalized vectors of a shortest
formula over $F$.
Why should a shortest decomposition supply the third condition?
A nonzero vector annihilating all the partial products would give
a nontrivial $K$-linear relation among the summands.

\begin{lemma}[Independence and spanning]\label{lem:rowspan}
For any finite extension $K/F$ and $t\ge1$, the rows
$P_j(x)=\prod_i\ell_{ij}(x_i)$ of a shortest decomposition
of $Z_{t,\lambda}$ are independent over $F$. For $\lambda\ne0$
they are independent over $K$ as $K$-valued functions as well.

For arbitrary vectors $z_i,v\in K^N$, if $v\cdot z_J=0$ for every
$J\subseteq T$, then
\[
             \sum_j v_j\prod_i(x_i+z_i(j)y_i)=0
                         \qquad(x_i,y_i\in K).
\]
For endpoint data, $V_T=K^N$.
\end{lemma}

\begin{proof}
An $F$-linear dependence lets us eliminate a row in favour of the
others, absorbing each new coefficient into its row's first factor.
This contradicts minimality. If $\sum_j g_jP_j(x)=0$ for all $x$
with $g_j\in K$ and $g_k\ne0$, choose $r$ with $\lambda(rg_k)\ne0$
by Lemma~\ref{lem:pairing}. Applying $\lambda(r\,\cdot\,)$ gives
an $F$-linear dependence with nonzero coefficient at $k$.

Expand the product in the second assertion. The coefficient
of $\prod_{i\in J}y_i\prod_{i\notin J}x_i$ is $v\cdot z_J$.
Finally, if $V_T$ were proper, a nonzero linear functional on $K^N$
would vanish on it. Writing this functional as $v\cdot(-)$ gives
a contradiction to the third condition of Definition~\ref{def:partial}.
\end{proof}

\begin{proposition}[Data from a shortest decomposition]\label{prop:endpoints}
Let $K/F$ be quadratic, $\#F=q$, $\lambda\ne0$ and $t\ge1$.
For a shortest decomposition of length $N$, fix the vectors
$z_i$ by choosing any $0\ne u_{ij}\in\ker\ell_{ij}$ and setting
\begin{equation}\label{eq:kernelcoords}
 z_i(j)=-u_{ij}/u_{ij}^q .
\end{equation}
There are weights $w_j$ giving endpoint data for these vectors and
satisfying, for each row,
\[
 P_j(x)=w_j\prod_i\bigl(x_i+z_i(j)x_i^q\bigr).
\]
The labels satisfy
\[
      z_i(j)=z_i(k)
       \quad\Longleftrightarrow\quad
      \kappa(\ell_{ij})=\kappa(\ell_{ik})
                       \qquad(i\in T,\ 1\le j,k\le N).
\]
\end{proposition}

\begin{proof}
By Lemmas~\ref{lem:nonzero} and~\ref{lem:frobenius} we can write
\[
 \lambda(x)=a x+a^q x^q,\quad
 \ell_{ij}(x)=c_{ij}(x+z_i(j)x^q),\quad
 z_i(j)=c_{ij}^q/c_{ij},\quad w_j=\prod_i c_{ij},
\]
with $a,c_{ij}$ nonzero. At any $0\ne u\in\ker\ell_{ij}$ we get
$-u/u^q=c_{ij}^q/c_{ij}$, so \eqref{eq:kernelcoords} is independent
of the choice at each entry. Multiplication along a row gives the
formula for $P_j$, and Lemma~\ref{lem:frobenius} gives the test
for equal kernels. The decomposition is now exactly the hypothesis of
Lemma~\ref{lem:moments}. Since $t\ge1$, the empty and full subsets
are distinct, so the first condition holds. Also $w_jz_T(j)=w_j^q$.
Raising a vanishing sum of weights to the $q$th power therefore
gives the second condition.

If $v$ satisfies the hypothesis of the third condition, set
$y_i=x_i^q$ in Lemma~\ref{lem:rowspan}. This gives
$\sum_j (v_j/w_j)P_j(x)=0$ for all $x$. Independence over $K$
forces $v=0$.
\end{proof}

\paragraph{Why split the axes?}
For $\varnothing\ne I\subsetneq T$, the next lemma bounds
$h(I)+h(I^c)$ by starting with two orthogonal spaces. Each arrow
adds one dimension.
\[
 V_I\ \xleftarrow{\ \text{adjoin } z_I\ }\ A_I
 \quad\perp_w\quad
 B_{I^c}\ \xrightarrow{\ \text{adjoin }\mathbf1\ }\ V_{I^c}.
\]

\begin{lemma}[Complementary dimensions]\label{lem:cap}
For endpoint data over any field $K$ the symmetric bilinear pairing
\[
              (u,v)_w=\sum_j w_j u_jv_j
\]
is nondegenerate. For every $I\subseteq T$, $A_I$ is orthogonal
to $B_{I^c}$ in this pairing. If $I\ne T$, then
\[
 z_I\notin A_I,\qquad \mathbf1\notin B_I,\qquad
 B_I=\{v\in V_I:w\cdot v=0\}.
\]
For $\varnothing\ne I\subsetneq T$ we have
\[
 \dim A_I=\dim B_I=h(I)-1,\qquad h(I)+h(I^c)\le N+2 .
\]
\end{lemma}

\begin{proof}
Test the pairing on the coordinate vectors and use $w_j\ne0$.
For $J\subsetneq I$ and $\varnothing\ne L\subseteq I^c$,
$J\cup L$ is nonempty and proper in $T$, so
$(z_J,z_L)_w=w\cdot z_{J\cup L}=0$. This proves orthogonality.
When $I\ne T$, $z_{I^c}\in B_{I^c}$ pairs nontrivially with $z_I$,
and $\mathbf1\in A_{I^c}$ pairs nontrivially with $\mathbf1$.
These give the two noncontainments. Moreover $w\cdot v$ vanishes
on $B_I$, and $V_I$ is generated by $B_I$ and $\mathbf1$. This
proves the kernel description.

For nonempty proper $I$, adjoining just the omitted generator to
either space gives $V_I$, proving both dimension equalities.
Orthogonality and nondegeneracy give $\dim A_I+\dim B_{I^c}\le N$.
Adding back the two omitted dimensions proves the bound.
\end{proof}

When the dimension bound is sharp it also identifies a subspace.
Write $W^{\perp_w}=\{u\in K^N:(u,v)_w=0\ \text{for every }v\in W\}$.

\begin{lemma}[Equality for complementary dimensions]\label{lem:intersection}
For endpoint data, let $\varnothing\ne I\subsetneq T$ and $J=I^c$.
If $h(I)+h(J)=N+2$, then
\[
                         V_J^{\perp_w}=A_I\cap B_I .
\]
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:cap}, $A_I\subseteq B_J^{\perp_w}$. The dimensions
agree since $\dim A_I+\dim B_J=N$ and the pairing is nondegenerate.
As $V_J=B_J+\langle\mathbf1\rangle$, its orthogonal complement
consists of the $u\in A_I$ with $w\cdot u=0$. Within $V_I$ this last
condition is exactly membership in $B_I$.
\end{proof}

\section{When the dimension increases by one}\label{sec:rigidity}

Work with endpoint data over any field $K$. Our goal is a split
where both sides have dimension at least twice their size. We
might try to add one axis at a time, requiring two new dimensions
at each step. To see what could prevent this, first consider a step
that gives only one new dimension.

\begin{lemma}\label{lem:unitgrowth}
For $i\notin I$ write $I'=I\cup\{i\}$ and assume $I'\ne T$.
Then $h(I')\ge h(I)+1$. If $I\ne\varnothing$ and equality holds,
then
\[
                         z_i A_I=B_I .
\]
\end{lemma}

\begin{proof}
We have $V_I\subseteq A_{I'}$, giving the inequality by
Lemma~\ref{lem:cap}. At equality $V_I=A_{I'}$. For each
$J\subsetneq I$, the product $z_i z_J$ belongs to both $A_{I'}$
and $B_{I'}$, since $J\cup\{i\}$ is nonempty and proper in $I'$.
Thus $z_i z_J\in V_I$ and $w\cdot(z_i z_J)=0$. Lemma~\ref{lem:cap}
puts this vector in $B_I$. Multiplication by $z_i$ is injective
because all entries are nonzero, and $A_I,B_I$ have equal dimension.
\end{proof}

\begin{lemma}\label{lem:smallsets}
If $t\ge2$ then $h(\{i\})\ge2$. If $t\ge3$ and $i\not\sim k$,
then $h(\{i,k\})\ge4$.
\end{lemma}

\begin{proof}
The empty product is nonzero since $w\cdot\mathbf1\ne0$.
Apply Lemma~\ref{lem:unitgrowth} starting with the empty set.
Starting instead with $\{k\}$, a gain of just one would give
$z_i\mathbf1\in B_{\{k\}}=\langle z_k\rangle$, forcing $i\sim k$.
\end{proof}

If two axes each give only one new dimension, their quotient will
preserve both $A_I$ and $B_I$. The next lemma explains why this
forces proportionality. For stabilizers of codes and of products of codes see
\cite[Definition~2.6]{Rand} and~\cite[Theorem~3.3]{MZ}. Here the
same diagonal action must preserve two spaces, each omitting a
different product. This is the step that needs the condition
on sums over subsets of rows.

\begin{lemma}[Diagonal actions]\label{lem:diagonal}
Let $\varnothing\ne I\subsetneq T$. If coordinatewise multiplication
by $D\in K^N$ preserves both $A_I$ and $B_I$, then
$D=c\mathbf1$ for some $c\in K$.
\end{lemma}

\begin{proof}
Since $\mathbf1\in A_I$, we have $D\in A_I$. Put
\[
                c=\frac{w\cdot D}{w\cdot\mathbf1},
           \qquad u=D-c\mathbf1 .
\]
Multiplication by $u$ still preserves both spaces. Moreover
$u\in V_I$ and $w\cdot u=0$, so $u\in B_I$ by Lemma~\ref{lem:cap}.
Suppose $u_a\ne0$ for some row $a$.

\smallskip\noindent
\emph{Reducing to a constant on a support.}
Start with $p=u$ and visit each row $j$ once. If $p_j=p_a$ do
nothing. Otherwise replace $p$ by $p^2-p_jp$.
This preserves nonvanishing at $a$, since $p_a(p_a-p_j)\ne0$,
and makes the entry at $j$ zero. Each earlier entry that was zero
or equal to the entry at $a$ still has that property. Multiplication
by the new vector preserves both spaces by composition and linearity,
and the vector itself stays in $B_I$ because $p\in B_I$ and
$pB_I\subseteq B_I$. At the end, $p$ has the same nonzero value
$p_a$ throughout its support $S$.

\smallskip\noindent
\emph{Testing all partial products.}
For $J\subsetneq T$ let $U=J\cap I$ and $L=J\cap I^c$.
We claim
\[
                   (pw)\cdot z_J=(p z_U,z_L)_w=0 .
\]
If $L\ne I^c$, then $z_L\in A_{I^c}$ and $p z_U\in B_I$.
For $U=\varnothing$ the latter is $p\in B_I$, and otherwise
it follows from $pB_I\subseteq B_I$. If $L=I^c$, then
$U\subsetneq I$, so $p z_U\in A_I$ and $z_L\in B_{I^c}$.
Lemma~\ref{lem:cap} gives zero in both cases.

At $J=\varnothing$ this shows $p_a\sum_{j\in S}w_j=0$.
The second condition of Definition~\ref{def:partial} now gives
$\sum_{j\in S}w_jz_T(j)=0$ and hence $(pw)\cdot z_T=0$ as well.
The third condition forces $pw=0$, contradicting $p_aw_a\ne0$.
\end{proof}

\begin{proposition}[Choosing between two axes]\label{prop:twogrowth}
Let $I\ne\varnothing$ and $i,k\notin I$. Suppose both
$I\cup\{i\}$ and $I\cup\{k\}$ are proper in $T$.
If each of the two additions to $I$ increases $h$ by exactly one,
then $i\sim k$. In particular, when $\#I+3\le t$ and $i\not\sim k$,
at least one of the two additions increases $h$ by at least two.
\end{proposition}

\begin{proof}
At unit growth Lemma~\ref{lem:unitgrowth} gives
$z_i A_I=z_k A_I=B_I$. Thus $D=z_i/z_k$ preserves $A_I$.
It preserves $B_I$ too, since $D(z_k x)=z_i x$ for $x\in A_I$.
By Lemma~\ref{lem:diagonal}, $D$ is constant, with nonzero entries.
This proves proportionality. The last assertion follows from
the lower bound in Lemma~\ref{lem:unitgrowth}.
\end{proof}

\section{A second column for a repeated class}\label{sec:blocks}

Proposition~\ref{prop:twogrowth} helps when we can choose between
two classes. What if many of the remaining axes belong to a single
class? We will set aside an axis of another class that works with
\emph{any} subset of the repeated class. Here the size of the base
field enters the argument.

\begin{lemma}[Paired evaluations]\label{lem:paired}
Let $z_i\in K^N$ over any field $K$. Take $b$ axes in a set $B$,
all proportional to an axis $x$, and take $y\notin B$.
Suppose there are $b+1$ pairs of rows $e(a,0),e(a,1)$ such that
\[
 z_x(e(a,0))=z_x(e(a,1))=u_a,\qquad
 z_y(e(a,0))\ne z_y(e(a,1)),
\]
where the $u_a$ are distinct. Then $h(B\cup\{y\})\ge2(b+1)$.
\end{lemma}

\begin{proof}
To isolate the row $e(a,d)$, $d\in\{0,1\}$, use the vector
\[
 \bigl(z_y-z_y(e(a,1-d))\mathbf1\bigr)
                     \prod_{c\ne a}(z_x-u_c\mathbf1).
\]
Assign the $b$ factors in the product bijectively to the axes in $B$.
Each factor is an affine function of the vector on its assigned axis,
by proportionality. Expanding thus puts the vector in $V_{B\cup\{y\}}$.
On the chosen rows, the product kills every other pair, and the
first factor kills the other row of pair $a$. At $e(a,d)$ all
factors are nonzero. Evaluation at these rows proves the independence
of the $2(b+1)$ vectors.
\end{proof}

Return to a quadratic extension with $\#F=q$ and $\lambda\ne0$.
Suppose $t\ge q+2$. Fix a decomposition with $N$ rows and vectors
$z_i$ such that $z_i(j)=z_i(k)$ exactly when the labels of rows $j,k$
on axis $i$ agree, using the convention of Lemma~\ref{lem:cover}.
For the next two lemmas we do not require minimality or the other
properties of endpoint data.

\begin{lemma}[Blocks and axes]\label{lem:deficient}
Proportionality is an equivalence relation on the axes. Fix one
axis $x$ and group rows by their label on $x$, with a block $D_b$
for each $b\in G$, possibly empty. There are a set $S$ of labels
and a set $U$ of axes such that
\[
                  \#U<\#S\le q+1,\qquad [x]\subseteq U,
\]
where $[x]$ denotes the proportionality class of $x$.
For every $r\notin U$ and $b\in S$, two rows in $D_b$ have
different entries in $z_r$.
\end{lemma}

\begin{proof}
The equivalence follows by taking the identity, inverses and
products of nonzero scalars. Let $T_b$ be the set of axes $i$
on which $z_i$ is constant on $D_b$. Suppose we could choose a
different axis $i(b)\in T_b$ for each $b$. On that axis choose
the common label of $D_b$, or any label for an empty block.
These $q+1<t$ choices cover every row. Inequality~\eqref{eq:cover}
would give $N+t\le N+q+1$, a contradiction.

By Hall's marriage theorem some $S$ has
$\#U<\#S$ for $U=\bigcup_{b\in S}T_b$. Since $S$ is nonempty and
each $T_b$ contains $[x]$, we have $[x]\subseteq U$. Outside $U$
the vectors are nonconstant on every block indexed by $S$.
\end{proof}

\begin{lemma}[A companion for each class]\label{lem:companion}
For every $x$ there is an axis $r\not\sim x$ such that for every
$y\sim r$ and $B\subseteq[x]$,
\[
           \#B+2\le t,\qquad h(B\cup\{y\})\ge2(\#B+1).
\]
\end{lemma}
\begin{proof}
Take $r\notin U$ in Lemma~\ref{lem:deficient}, possible since
$\#U<\#S\le q+1<t$. For $b=\#B$ we have $b\le\#U$, so
$b+2\le t$. Choose $b+1$ labels in $S$. In each block take two
rows separated by $z_r$. They are also separated by $z_y$ because
$y\sim r$. The values of $z_x$ agree within each block and differ
between blocks. Now apply Lemma~\ref{lem:paired}.
\end{proof}

\section{Splitting the axes and proving doubling}\label{sec:doubling}

By the time we identify a repeated class, we might have used up
all the axes in its companion class. We therefore choose the split
in two stages. First retain at least one representative of every
class. Then choose the particular axis to keep.

\begin{lemma}[Splitting the axes]\label{lem:splitaxes}
Let $T$ have $t\ge4$ elements, let $\sim$ be an equivalence relation
on $T$ and let $h$ be a nonnegative integer-valued function on
subsets of $T$. Assume the following.
\begin{enumerate}
\item Singletons have value at least two, and pairs from different
classes have value at least four.
\item If $\varnothing\ne I\subseteq T$ with $\#I+3\le t$ and
$i,k\notin I$ belong to different classes, adding at least one
of $i,k$ to $I$ increases $h$ by at least two.
\item For each $x\in T$ there exists $r\not\sim x$ such that for
every $y\sim r$ and every $B\subseteq[x]$,
\[
        \#B+2\le t,\qquad h(B\cup\{y\})\ge2(\#B+1).
\]
We call $r$ a companion of $x$.
\end{enumerate}
Then some nonempty proper $I\subset T$ satisfies
\[
               h(I)\ge2\#I,\qquad h(I^c)\ge2\#I^c .
\]
In the setting of Lemma~\ref{lem:deficient}, use the same vectors
$z_i$ to define $h(I)=\dim_K V_I$ and proportionality $\sim$.
Then conditions 1 and 2 together with $h(I)+h(I^c)\le N+2$
for every nonempty proper $I$ imply $2t\le N+2$.
\end{lemma}

\begin{proof}
Think of a set $J$ as the axes still available. We require
\[
                           h(J^c)\ge 2\#J^c .
\]
Initially $J=T$ works. If $\#J\ge3$ and $i,k\in J$ belong to
different classes, we can remove one of them while retaining the
inequality. Indeed, if $J^c=\varnothing$, use the singleton bound.
Otherwise apply the second hypothesis to $J^c$.

\smallskip\noindent
\emph{Retaining every class.}
Choose a smallest $J$ satisfying the inequality and containing
an element of every class. At most one class occurs more than once.
If two classes did, we could choose an axis from each and remove
one as above, still retaining both classes. Write $[x]$ for the
repeated class, or take any $x$ if none is repeated.

\smallskip\noindent
\emph{Retaining one axis.}
Choose a companion $r$ for $x$ and take $y\in J$ with $y\sim r$.
Since $r\not\sim x$, the only member of $[r]$ still in $J$ is $y$.
Take a smallest $I\subseteq J$ satisfying the same inequality
$h(I^c)\ge2\#I^c$, with $y\in I$ and $\#I\ge2$.
The set $J$ itself is eligible since it also contains a
representative of $[x]$. Figure~\ref{fig:selection} shows how the
two choices interact.

If $\#I=2$, the two axes belong to different classes. Thus
$h(I)\ge4$, and $I$ is proper as $t\ge4$. If $\#I\ge3$,
all members of $I\setminus\{y\}$ must be equivalent. Otherwise
we could remove one of two inequivalent members, keeping $y$
and at least two axes in total. Since only $[x]$ could occur
more than once in $J$, this puts $B=I\setminus\{y\}$ inside $[x]$.
The companion property gives $h(I)\ge2(\#B+1)=2\#I$ and
$\#I+1=\#B+2\le t$. This proves the split. In the stated application
$t\ge q+2\ge4$ and Lemma~\ref{lem:companion} supplies the third
condition. Adding the dimension bounds and using the upper bound gives
$2t\le N+2$.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=0.78cm,y=0.78cm,font=\small,
  axis/.style={draw,circle,inner sep=0pt,minimum size=4.9mm},
  circ/.style={axis,draw=ink,very thick}]
\node at (2,1.4) {$J$ retains every class};
\node at (10.4,1.4) {$I$ retains $y$};
\foreach \i in {0,1,2,3,4} {
   \node[axis] at (\i,0.5) {$x_{\i}$};
}
\draw[rounded corners=3pt] (-.48,0) rectangle (4.48,1);
\node[circ] at (0,-.68) {$y$};
\node[axis] at (1.5,-.68) {$u$};
\node[axis] at (3,-.68) {$v$};
\node at (4,-.68) {$\cdots$};
\draw[->,thick] (5,0)--node[midway,above,align=center,font=\footnotesize]
{minimize\\again} (7.4,0);
\node[axis] at (9.4,.5) {$x_1$};
\node[axis] at (10.4,.5) {$x_3$};
\node[axis] at (11.4,.5) {$x_4$};
\draw[rounded corners=3pt] (8.92,0) rectangle (11.88,1);
\node[circ] at (10.4,-.68) {$y$};
\end{tikzpicture}
\caption{Schematic of the case $\#I\ge3$. Circles represent axes. The boxes
group the remaining members of $[x]$. Each other class has one
representative in $J$. The second choice keeps the representative
$y$ of the companion class and a subset of $[x]$. Both choices
require $h(L^c)\ge2\#L^c$, first for $L=J$ and then for $L=I$.}
\label{fig:selection}
\end{figure}

\begin{theorem}[Lower bound beyond interpolation]\label{thm:afterthreshold}
Let $K/F$ be quadratic with $\#F=q$ and $\lambda\ne0$.
For every $t\ge q+2$, corresponding to $t-1\ge q+1$ inputs,
\[
                            M_{t-1}=R_t\ge2t-2 .
\]
\end{theorem}

\begin{proof}
Take a shortest decomposition of length $N=R_t$ and choose endpoint
data as in Proposition~\ref{prop:endpoints}. Use the same vectors
$z_i$ for both the dimension and kernel arguments.
We have $t\ge4$. Lemma~\ref{lem:smallsets} gives the initial
bounds of Lemma~\ref{lem:splitaxes}, and
Proposition~\ref{prop:twogrowth} gives the increment condition.
The equality test for kernels is exactly what we need for
Lemmas~\ref{lem:deficient} and~\ref{lem:companion}.
Finally Lemma~\ref{lem:cap} supplies the upper bound for
complementary sets. Thus $2t\le N+2$.
\end{proof}

\begin{theorem}[Doubling]\label{thm:doubling}
Let $K/F$ be quadratic with $\#F=q$. For every nonzero
$\lambda\in K^\vee$,
\[
        M_q=R_{q+1}=q+1,\qquad M_{q+1}=R_{q+2}=2(q+1).
\]
A formula~\eqref{eq:output} of length $s$ for multiplying $q+1$
elements of $K$ exists exactly when $s\ge2(q+1)$.
\end{theorem}

\begin{proof}
At $t=q+2$ the lower bound of Theorem~\ref{thm:afterthreshold}
is $2(q+1)$. Theorem~\ref{thm:threshold} gives $R_{q+1}=q+1$,
so expanding one more input by Corollary~\ref{cor:upper}
attains the lower bound. Choose a nonzero coordinate functional
on $K$ and use Proposition~\ref{prop:output} and zero rows to
obtain the assertion about lengths.
\end{proof}

\section{What a shortest formula must satisfy at doubling}\label{sec:equality}

For $n=q+1$ inputs, the upper and lower bounds in the splitting
argument agree. Keeping the individual rows throughout that
argument lets us read the equality conditions on the kernel labels
of the given formula. We use the vectors $z_i$ from~\eqref{eq:kernelcoords}
for every shortest decomposition over a finite field.

\begin{theorem}[Structure at doubling]\label{thm:structure}
Let $K/F$ be quadratic, $\#F=q$, $\lambda\ne0$, $t=q+2$ and
$N=2(q+1)$. In every decomposition of $Z_{t,\lambda}$ of length $N$,
one can choose weights as in Proposition~\ref{prop:endpoints}
with the following property.
There is a partition $T=I\sqcup J$ into nonempty sets with
$h(I)\ge2\#I$ and $h(J)\ge2\#J$. For every such partition,
\begin{equation}\label{eq:tight}
\begin{aligned}
 h(I)&=2\#I, & A_I\cap B_I&=V_J^{\perp_w},\\
 h(J)&=2\#J, & A_J\cap B_J&=V_I^{\perp_w}.
\end{aligned}
\end{equation}
\end{theorem}

\begin{proof}
Theorem~\ref{thm:doubling} gives minimality. Fix the weights from
Proposition~\ref{prop:endpoints}. The argument of
Theorem~\ref{thm:afterthreshold} supplies a partition.
For any partition satisfying the two lower bounds we have
\[
           2t\le h(I)+h(J)\le N+2=2t .
\]
Thus both lower bounds are equalities. Lemma~\ref{lem:intersection}
applies in both orders, with the same weights. This last argument
works for any endpoint data with $N+2=2t$.
\end{proof}

\paragraph{Bounding a partially chosen set.}
Suppose we have selected some axes $I$ and set $J=I^c$.
A large $h(I)$ might already rule out the desired length, even if
we do not know $h(J)$. To see this, track $h(I)+2\#J$ as we move
one axis at a time from $J$ to $I$.
Figure~\ref{fig:transfer} shows what we need from each move.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\node at (0,1.1) {Selected};
\node at (4,1.1) {Remaining};
\node at (8,1.1) {Sum};
\foreach \x in {0,4,8} {
  \draw[rounded corners=2pt] (\x-1.6,.1) rectangle (\x+1.6,.8);
  \draw[rounded corners=2pt] (\x-1.6,-1.6) rectangle (\x+1.6,-.9);
}
\node at (0,.45) {$h(I)$};
\node at (4,.45) {$2\#J$};
\node at (8,.45) {$h(I)+2\#J$};
\node at (0,-1.25) {$h(I')$};
\node at (4,-1.25) {$2\#J'$};
\node at (8,-1.25) {$h(I')+2\#J'$};
\draw[->,thick,ink] (0,.08)--node[right]{gain $\ge2$} (0,-.88);
\draw[->,thick] (4,.08)--node[right]{loss $2$} (4,-.88);
\draw[->,thick,ink] (8,.08)--node[right]{gain $\ge0$} (8,-.88);
\end{tikzpicture}
\caption{Choose $i\in J$ with $h(I\cup\{i\})\ge h(I)+2$.
Moving it to $I$ gives $I'=I\cup\{i\}$ and $J'=J\setminus\{i\}$.
The sum cannot decrease. For endpoint data and a nonempty proper
split, $h(J)\ge2\#J$ bounds the sum by $N+2$.}
\label{fig:transfer}
\end{figure}

\begin{lemma}[Keeping axes in reserve]\label{lem:remaining}
Let $(z,w)$ be endpoint data over any field with $t\ge4$, and
let $\sim$ denote proportionality of the vectors $z_i$, and assume
that for every $x\in T$ there exists $r\not\sim x$ such that
\[
 \forall y\sim r,\quad\forall B\subseteq[x],\qquad
 \#B+2\le t,\qquad h(B\cup\{y\})\ge2(\#B+1).
\]
Consider these two conditions on $J\subseteq T$.
\begin{enumerate}
\item[(a)] $J$ meets every proportionality class.
\item[(b)] $\#J\ge2$ and some $y\in J$ has the following property.
For each class $C$ with $\#(C\cap J)\ge2$, one has $y\notin C$
and $h(B\cup\{y\})\ge2(\#B+1)$ for every $B\subseteq C$.
Here $B$ may include axes already in $I=J^c$.
\end{enumerate}
Condition (b) holds in particular for any set of at least two
pairwise nonproportional axes. If $J\ne T$ satisfies (a) or (b), then
\begin{equation}\label{eq:remaining}
                       h(J^c)+2\#J\le N+2 .
\end{equation}
\end{lemma}

\begin{proof}
For pairwise nonproportional axes the condition on $y$ is vacuous.
We argue by induction on $\#J$. Put $I=J^c$, which is nonempty.
If $h(J)\ge2\#J$ and $J\ne\varnothing$ we are done by
Lemma~\ref{lem:cap}.

Otherwise it suffices to find, in a set $J$ of size at least three,
two nonproportional axes such that deleting either preserves (a)
or (b). Proposition~\ref{prop:twogrowth} lets us move one of them
to $I$ with a gain of at least two. The new sum in
Figure~\ref{fig:transfer} is at most $N+2$ by induction, so the
old sum is as well.

In case (a), if two classes are repeated in $J$, take one axis
from each. Either deletion preserves (a). If at most one class
is repeated, take it as $[x]$, or pick any $x$ when none is
repeated. Choose $y\in J$ in the companion class of $x$.
Then $J$ also contains a representative of $[x]$, and (b) holds.

In case (b), if $\#J=2$ its members are nonproportional since $y$
lies outside every repeated class. Lemma~\ref{lem:smallsets}
finishes this case. For $\#J\ge3$, if $J\setminus\{y\}$ lies in
a single class, use (b) with $B=J\setminus\{y\}$ to finish.
Otherwise take two nonproportional axes in $J\setminus\{y\}$.
Either deletion preserves (b) with the same $y$.
\end{proof}

\begin{proposition}[A bound before completing the split]\label{prop:prefix}
Let $K/F$ be quadratic, $\#F=q$, $\lambda\ne0$ and $t\ge q+2$.
Fix any shortest decomposition of length $N$. For nonempty $I$,
suppose $J=I^c$ satisfies (a) or (b) of Lemma~\ref{lem:remaining},
or that $J\ne\varnothing$ and $h(J)\ge2\#J$. Then
\[
                        h(I)+2\#J\le N+2 .
\]
At $t=q+2$ this gives $h(I)\le2\#I$, in particular for every
nonempty $I$ leaving a representative of each class outside $I$.
\end{proposition}
\begin{proof}
Proposition~\ref{prop:endpoints} and Lemma~\ref{lem:companion}
give the hypotheses of Lemma~\ref{lem:remaining}. Use that lemma
in the first two cases and Lemma~\ref{lem:cap} in the last.
At doubling $N+2=2t$.
\end{proof}

\begin{corollary}[Exact increments]\label{cor:increments}
In Proposition~\ref{prop:prefix} let $t=q+2$. Take sets
$I_1,\ldots,I_m$, $m\ge1$, with $\#I_1=1$ and $\#I_m=m$,
and impose the condition on the complement only for $I_m$.
If $h(I_{k+1})\ge h(I_k)+2$ for $1\le k<m$, then $h(I_k)=2k$
for all $1\le k\le m$. Every increment is exactly two.
The sets need not be nested.
\end{corollary}
\begin{proof}
Lemma~\ref{lem:smallsets} gives $h(I_1)\ge2$.
The increments give $2k\le h(I_k)\le h(I_m)-2(m-k)$.
Now use $h(I_m)\le2m$.
\end{proof}

\paragraph{A restriction on three variables.}
The conditions on the complement can be met at every size from
two to $t$. This gives a consequence that requires no advance
information on the proportionality classes.

\begin{proposition}\label{prop:partial}
For any family of vectors $z_i$ and $2\le r\le t$ there is a set
of $r$ axes satisfying (a) or (b) of Lemma~\ref{lem:remaining}.
Consequently, for any shortest decomposition in the setting of
Proposition~\ref{prop:prefix} and each $1\le k\le t-2$, some
$k$-element set $I$ has such a complement and satisfies
\[
                      h(I)+2t\le N+2+2k .
\]
For any vectors and any $I$, if $h(I)<2^{\#I}$, the family
$(z_L)_{L\subseteq I}$ is linearly dependent over $K$.
\end{proposition}
\begin{proof}
Choose one representative per class. If there are at most $r$
representatives, extend the set to size $r$. Otherwise take any
$r$ of them. Use the resulting set for $J$ with $r=t-k$ and apply
Proposition~\ref{prop:prefix}. Independence would require
$2^{\#I}$ dimensions in $V_I$.
\end{proof}

\begin{corollary}\label{cor:three}
For every decomposition in Theorem~\ref{thm:structure} with $q\ge3$
there is a set $I$ of three axes with $h(I)\le6$. The eight products
indexed by subsets of $I$ are linearly dependent over $K$.
\end{corollary}
\begin{proof}
We have $t\ge5$ and $N+2=2t$. Apply Proposition~\ref{prop:partial}
with $k=3$.
\end{proof}

\paragraph{Counting the formulas with a two-direction axis.}
Expanding an input in a basis gives two groups of terms. We now
characterize and count the formulas in which some axis, possibly
the one paired with the output, uses only two kernel directions.
For each axis $i$ write
\[
             B_i=\{\kappa(\ell_{ij}):1\le j\le N\}.
\]
We use the scalar equivalence of Corollary~\ref{cor:dualclasses}.
Each $B_i$ is unchanged by this equivalence.

\begin{theorem}[Two kernel directions at doubling]\label{thm:paircount}
Let $[K:F]=2$, $\#F=q$, $\lambda\ne0$, $t=q+2$ and $N=2(q+1)$.
In a length-$N$ decomposition of $Z_{t,\lambda}$, if $\#B_i=2$
then each of these directions occurs $q+1$ times and every
other axis uses all $q+1$ directions. For any fixed $i$ and
unordered pair $B_i$, the classes arise from two independent
choices of a threshold decomposition class, one for each of the
two contractions described below. In total the number of classes
with $\#B_i=2$ for some $i$ is
\begin{equation}\label{eq:paircount}
             (q+2)\binom{q+1}{2}(q+1)^{2q-2}.
\end{equation}
\end{theorem}
\begin{proof}
Fix $i$, order the two directions once and take nonzero
representatives $a_0,a_1$. Let $\alpha_0,\alpha_1$ be the dual
basis. Put $\mu_k(x)=\lambda(a_k x)$, so both $\mu_k$ are nonzero.
At $x_i=a_k$ the surviving rows are precisely those on which
$\ell_{ij}$ is a nonzero multiple of $\alpha_k$, with kernel
$[a_{1-k}]$. Indeed the factors are nonzero by minimality and
each vanishes on exactly one of $a_0,a_1$. The groups are disjoint.
Each has size at least
$R_{q+1}(\mu_k)=q+1$ by Theorem~\ref{thm:threshold}. Since there
are $2(q+1)$ rows altogether, both groups have size $q+1$.

Normalize each surviving factor on axis $i$ to $\alpha_k$ by
absorbing $\ell_{ij}(a_k)$ into a fixed remaining axis. Removing
axis $i$ now gives a shortest decomposition $D_k$ of
$Z_{q+1,\mu_k}$. Conversely, writing $y$ for the remaining variables
in a fixed order, we have
\[
            Z_{t,\lambda}(x)
             =\alpha_0(x_i)D_0(y)+\alpha_1(x_i)D_1(y).
\]
Thus each pair of choices gives a formula. Equivalences within
the two groups extend to the combined formula. Conversely any
equivalence of the combined formulas with axis $i$ and pair fixed
must preserve the two groups because their kernel directions
differ. On the normalized axis its rescaling factors must all be
one. It therefore gives precisely an equivalence within each
group. This proves the asserted bijection for fixed $i$ and pair.

By Lemma~\ref{lem:transversal} each remaining axis already uses
$q+1$ directions within the first group. Since $q+1>2$, the
chosen axis is unique. There are $q+2$ choices of axis and
$\binom{q+1}{2}$ pairs. By Corollary~\ref{cor:dualclasses} and
Theorem~\ref{thm:count} with $n=q$, each group contributes
$(q+1)^{q-1}$ classes. Multiplying gives~\eqref{eq:paircount}.
\end{proof}

For $q=2$ the count is $4\cdot3\cdot3^2=108$. It includes the
paired output among the four possible axes. The next example
shows why this count describes only part of the optimal formulas.

\begin{example}[A shortest formula with three directions on every axis]\label{ex:binary}
Let $F=\mathbb F_2$ and $[K:F]=2$. For $z\in K\setminus F$,
$z^3=1$ and $z^2=z+1$. Write $x=A(x)+B(x)z$ and $C=A+B$.
The following six rows give a formula for three inputs.
\[
\begin{array}{c|ccc}
  v_j & \ell_{1j}&\ell_{2j}&\ell_{3j}\\ \hline
  1&A&A&A\\
  1&A&B&C\\
  z&B&A&C\\
  z&C&C&B\\
  1+z&B&C&B\\
  1+z&C&B&A
\end{array}
\]
Indeed for inputs $a+bz,c+dz,e+fz$ the sum is
\[
 ace+ad(e+f)+bc(e+f)z+(a+b)(c+d)fz
   +\bigl(b(c+d)f+(a+b)de\bigr)(1+z).
\]
Expanding and using $2=0$, $z^2=z+1$ and $z^3=1$ gives their
product. Theorem~\ref{thm:doubling} proves optimality.
Each column has three distinct nonzero entries, and
$F^\times=\{1\}$. In particular, no permutation of the terms
puts the labels of any one column into a pair. Expanding an input
in a basis as in Corollary~\ref{cor:upper} uses only the two
coordinate forms on that input. Pairing the three output
vectors gives three distinct nonzero forms by Lemma~\ref{lem:pairing}.
Over $\mathbb F_2$ these have distinct kernel directions by
Lemma~\ref{lem:rays}, as do $A,B,C$.
\end{example}

\section{Growth with the number of inputs}\label{sec:bounds}

Here $K/F$ is again any quadratic extension, with $\lambda\ne0$.
We return to the one-variable count of Lemma~\ref{lem:count}.
It can start at \emph{any} arity. We will use both
the last rank in the interpolation range and the first one beyond it.

\begin{proposition}[Iterated lower bound]\label{prop:iterate}
Let $\#F=q$. For $t\ge1$ and $k\ge0$,
\[
 R_{t+1}\ge R_t+\left\lceil\frac{R_t}{q}\right\rceil,\qquad
 q^k R_{t+k}\ge(q+1)^k R_t .
\]
In particular,
\begin{equation}\label{eq:exponential}
                  q^k R_{q+k+1}\ge(q+1)^{k+1}.
\end{equation}
\end{proposition}

\begin{proof}
For integers $q>0$ and $r,s\ge0$, the inequality $(q+1)r\le qs$
is equivalent to $r+\lceil r/q\rceil\le s$. Both fail for $s<r$,
and for $s=r+h$ they reduce to $r\le qh$.
Apply this to Lemma~\ref{lem:count} for the first bound.
Iterating that lemma $k$ times gives the second. Start at $t=q+1$
and use $R_{q+1}=q+1$ for~\eqref{eq:exponential}.
\end{proof}

Equation~\eqref{eq:exponential} is an exponential lower bound for
fixed $q$. Compare the exact linear growth on an infinite base field
in Corollary~\ref{cor:infinite}. For related lower bounds, compare
\cite[Theorem~27]{B12} and~\cite[Theorem~1(1)]{B13}.

\begin{corollary}[Starting at the doubled rank]\label{cor:afterdoubling}
For $\#F=q$ and $j\ge0$,
\[
 R_{q+2+j}\ge2(q+1)+3j,\qquad
 q^jR_{q+2+j}\ge (q+1)^j\,2(q+1).
\]
In particular $R_t>2t-2$ for $t>q+2$.
\end{corollary}

\begin{proof}
Start at $R_{q+2}=2(q+1)$ by Theorem~\ref{thm:doubling}.
Whenever $R_t\ge2(q+1)>2q$, the ceiling in
Proposition~\ref{prop:iterate} is at least three. Induction gives
the linear estimate, which exceeds $2(q+2+j)-2$ for $j>0$.
The second estimate is the iterated bound of that proposition.
\end{proof}

For example, over the field of order four we obtain
$R_5=5$, $R_6=10$ and $R_7\ge13$.

For upper bounds we group the multiplication inputs into blocks.
We return to the notation $M_n=R_{n+1}$, since the input counts
add when we multiply the outputs of two formulas.
For the corresponding product bound for testers, compare
\cite[Lemma~6 and the proof of Theorem~21]{B12} and the
correspondence in~\cite[Theorem~1(1)]{B13}.

\begin{proposition}[Products in blocks]\label{prop:blocks}
For any extension $K/F$, formulas~\eqref{eq:output} of lengths $a,b$
on $m,n$ inputs give a formula of length $ab$ on $m+n$ inputs.
In finite degree, for $\lambda\ne0$ and $m,n,k,r\ge0$, this yields
\[
                 M_{m+n}\le M_m M_n,\qquad
                 M_{km+r}\le M_m^k M_r .
\]
For $[K:F]=2$, $\#F=q$ and $0\le r\le q$ we have
\begin{equation}\label{eq:blockupper}
                    M_{kq+r}\le(q+1)^k(r+1).
\end{equation}
\end{proposition}

\begin{proof}
Multiply the two expressions on disjoint input lists and distribute.
Each pair of summands contributes the concatenated list of linear
forms and the product of the two output vectors. For the first
inequality choose shortest formulas, using Proposition~\ref{prop:output}.
Induction on $k$ gives the second. Finally take $m=q$ and use
Theorem~\ref{thm:threshold} for $M_q$ and $M_r$.
\end{proof}

\begin{corollary}\label{cor:binary}
Over the two-element base field, a quadratic extension has $R_5=9$.
\end{corollary}

\begin{proof}
By Theorem~\ref{thm:doubling}, $R_4=6$. Consequently
Lemma~\ref{lem:count} gives $2R_5\ge3R_4=18$.
Conversely, multiplying in two pairs gives $R_5=M_4\le M_2^2=9$.
\end{proof}

For binary tensors, compare~\cite[Table~5, orbit~30]{BS} and the
corrected discussion of rank-nine tensors in~\cite[Corrigendum, \S1]{SLH}.
These references study tensors up to group actions.
Our counts in Theorems~\ref{thm:count} and~\ref{thm:paircount}
keep the tensor and all axis labels fixed. At $q=2$ the ranks
for $t=4,5$ already exceed $t$.

\paragraph{What changes at the boundary.}
Theorem~\ref{thm:classes} classifies every formula at the linear
bound in arbitrary degree $d\ge2$ with $n\ge2$. At the next input
count in degree two, Theorem~\ref{thm:doubling} determines the
minimum and Theorem~\ref{thm:structure} constrains the individual
formulas attaining it. Theorem~\ref{thm:paircount} classifies those
with a two-direction axis. Example~\ref{ex:binary} leaves a
further family to study even over the smallest field. A complete
classification at doubling and a general exact rank formula beyond
it remain open here.

\Needspace{7\baselineskip}
\section{Formalization in Lean}\label{sec:lean}

The formalization uses Lean~4.35.0 and Mathlib at revision
\texttt{56a005855ea1}. The project repository is
\url{https://github.com/ixixi/quadratic-multiplication-rank}.
It includes the supplement at \texttt{paper/supplement.pdf}.
Table~\ref{tab:lean} gives entry points into the proofs in the
namespace \texttt{QuadraticMultiplication}. For a complete index,
including the supplementary results, see \texttt{FORMALIZATION.md}.

\begin{table}[!htb]
\centering
\small
\begin{tabular}{@{}ll@{\qquad}l@{}}
\textbf{Result}&\textbf{Topic}&\textbf{Principal declaration}\\ \hline
\ref{prop:output} & Pairing the output & \texttt{multDecomposes\_iff}\\
\ref{thm:growth} & Linear lower bound & \texttt{rank\_lower}\\
\ref{thm:griesmer} & Recurrence & \texttt{rank\_griesmer}\\
\ref{thm:extract} & Recovering the shifts & \texttt{Formula.extract}\\
\ref{thm:plane} & Field generation & \texttt{Formula.Matches.generates}\\
\ref{thm:reconstruct} & Reconstruction & \texttt{Formula.reconstruct}\\
\ref{thm:classes} & Classification & \texttt{Formula.classification}\\
\ref{thm:simple} & Equality criterion & \texttt{rank\_simple\_iff}\\
\ref{thm:count} & Number of classes & \texttt{Formula.count}\\
\ref{lem:frobenius} & Kernel coordinates & \texttt{kernel\_label\_equiv}\\
\ref{thm:doubling} & Rank at the jump & \texttt{rank\_doubling}\\
\ref{thm:structure} & Equality at the jump & \texttt{doubling\_structure}\\
\ref{cor:three} & Three axes & \texttt{doubling\_dependent\_triple}\\
\ref{thm:paircount} & Two directions & \texttt{TwoDirections.count}\\
\ref{cor:afterdoubling} & Later arities & \texttt{rank\_exponential\_after\_doubling}
\end{tabular}
\caption{Selected results and their Lean declarations.}\label{tab:lean}
\end{table}

The parameter \texttt{n} has different roles. In \texttt{rank l (n+1)}
the first axis pairs with the output, leaving \texttt{n} inputs.
In \texttt{Formula.classification}, \texttt{n} counts free shifts,
so the number of inputs is \texttt{n+1}. In \texttt{TwoDirections.count},
the input count in \texttt{twoDirectionClasses} is specialized to $q+1$.
The file \texttt{checks/Verify.lean} checks the types and axioms.
All declarations in
Table~\ref{tab:lean} use only \texttt{propext}, \texttt{Classical.choice}
and \texttt{Quot.sound}.

For two steps, Lean also verifies a second proof. To count each
group in Theorem~\ref{thm:paircount},
the proof here uses Theorem~\ref{thm:count} and
Corollary~\ref{cor:dualclasses}. The formal proof uses the same
scalar count obtained directly from kernel arrays in Part~A of
the supplement. Likewise $R_4=6$ over the binary field in
Corollary~\ref{cor:binary} follows either from Theorem~\ref{thm:doubling}
or from repeated labels in Part~B. The file
\texttt{checks/EqualityExamples.lean} checks both steps by the
route used in this paper.

For related Lean proofs of basis expansion and the Griesmer
bound, see Cslib Frontier~\cite{CS}. Here we prove the step
from any length $s$ to $ds$ and work with lower bounds on the
number of nonzero evaluations. The project does not import Cslib Frontier.

\Needspace{4\baselineskip}
\paragraph{Acknowledgments and AI assistance.}
We thank the contributors to Lean and Mathlib. OpenAI Codex (GPT-6.3 Astra)
assisted with the proofs, the Lean formalization and the preparation
of this manuscript from the research notes. Suggestions from
Gemini, GPT and Claude informed the revision, including the
analysis of repeated kernels and the extension of the
classification and count to arbitrary degree.

\begingroup
\small
\Needspace{8\baselineskip}

\endgroup

\begin{thebibliography}{99}
\setlength{\itemsep}{1pt}

\bibitem{Survey} S.~Ballet, J.~Chaumine, J.~Pieltant, M.~Rambaud,
H.~Randriambololona and R.~Rolland, On the tensor rank of multiplication
in finite extensions of finite fields and related issues in algebraic geometry,
\href{https://doi.org/10.1070/RM9928}{\emph{Russian Math. Surveys}
\textbf{76} (2021), 29--89}. Author order and numbering from
\href{https://arxiv.org/abs/1906.07456v2}{arXiv:1906.07456v2} (2020).

\bibitem{Ballet} S.~Ballet,
Curves with many points and multiplication complexity in any extension
of $\mathbb F_q$,
\href{https://doi.org/10.1006/ffta.1999.0255}{\emph{Finite Fields Appl.}
\textbf{5} (1999), 364--377}.

\bibitem{BR} S.~Ballet and R.~Rolland,
Chaining multiplications in finite fields with Chudnovsky-type
algorithms and tensor rank of the $k$-multiplication,
in \href{https://doi.org/10.1007/978-3-031-19685-0_1}{\emph{CAI 2022}, LNCS \textbf{13706} (2022), 3--14}.
Numbering from \href{https://arxiv.org/abs/2410.12383v1}{arXiv:2410.12383v1} (2024).

\bibitem{BMS} M.~Bl\"aser, H.~Mayer and D.~Shringi,
On the multilinear complexity of associative algebras,
in \emph{STACS 2023}, LIPIcs \textbf{254} (2023), 12:1--12:18.
\href{https://doi.org/10.4230/LIPIcs.STACS.2023.12}{doi:10.4230/LIPIcs.STACS.2023.12}.

\bibitem{BS} M.~R.~Bremner and S.~G.~Stavrou,
Ranks of 0-1 arrays of size $2\times2\times2$ and $2\times2\times2\times2$,
\href{https://arxiv.org/abs/1112.0298v1}{arXiv:1112.0298v1} (2011).

\bibitem{B12} N.~H.~Bshouty,
Testers and their applications,
in \href{https://doi.org/10.1145/2554797.2554828}{\emph{ITCS 2014}, 327--352}.
Numbering from
\href{https://eccc.weizmann.ac.il/report/2012/011/}{ECCC TR12-011} (2012).

\bibitem{B13} N.~H.~Bshouty,
Multilinear complexity is equivalent to optimal tester size,
\href{https://eccc.weizmann.ac.il/report/2013/011/}{ECCC TR13-011} (2013).

\bibitem{CC} D.~V.~Chudnovsky and G.~V.~Chudnovsky,
Algebraic complexities and algebraic curves over finite fields,
\href{https://doi.org/10.1073/pnas.84.7.1739}{\emph{Proc. Natl. Acad. Sci. USA}
\textbf{84} (1987), 1739--1743}.

\bibitem{CS} \href{https://github.com/cslib-community/cslib-frontier}{Cslib Frontier}, revision \texttt{57deffba5aa1}.
\href{https://github.com/cslib-community/cslib-frontier/blob/57deffba5aa1438aa6968467c097315681bf5033/CslibFrontier/Foundations/LinearAlgebra/Tensor/PartitionRank/AllFields.lean}{\texttt{AllFields.lean}},
\texttt{exists\_multDecomp\_of\_basis}, and
\href{https://github.com/cslib-community/cslib-frontier/blob/57deffba5aa1438aa6968467c097315681bf5033/CslibFrontier/Foundations/Data/Code/Griesmer.lean}{\texttt{Griesmer.lean}},
\texttt{Cslib.Code.sum\_ceilDiv\_pow\_le\_card}.

\bibitem{DG} H.~F.~de Groote,
Characterization of division algebras of minimal rank and the structure of their
algorithm varieties,
\href{https://doi.org/10.1137/0212007}{\emph{SIAM J. Comput.}
\textbf{12} (1983), 101--117}.

\bibitem{EKM} R.~Elman, N.~Karpenko and A.~Merkurjev,
\emph{The Algebraic and Geometric Theory of Quadratic Forms},
\href{https://doi.org/10.1090/coll/056}{Amer. Math. Soc. Colloq. Publ. \textbf{56}},
Providence, RI, 2008. Numbering from the
\href{https://www.math.ucla.edu/~rse/oldbook/Kniga.pdf}{authors' online text},
\S20, pp.~80--81.

\bibitem{G} J.~H.~Griesmer, A bound for error-correcting codes,
\href{https://doi.org/10.1147/rd.45.0532}{\emph{IBM J. Res. Dev.}
\textbf{4} (1960), 532--542}.

\bibitem{LS} M.~Lavrauw and J.~Sheekey,
The tensor rank of semifields of order 16 and 81,
\href{https://doi.org/10.1016/j.laa.2022.02.015}{\emph{Linear Algebra Appl.} \textbf{643} (2022), 99--124}.
Numbering from \href{https://arxiv.org/abs/2102.01997v1}{arXiv:2102.01997v1} (2021).

\bibitem{MZ} D.~Mirandola and G.~Z\'emor,
Critical pairs for the Product Singleton Bound,
\href{https://doi.org/10.1109/TIT.2015.2450207}{\emph{IEEE Trans. Inform. Theory}
\textbf{61} (2015), 4928--4937}. Numbering from
\href{https://arxiv.org/abs/1501.06419v2}{arXiv:1501.06419v2} (2015).

\bibitem{Spectrum} Y.~Odagiri,
\emph{Rank Gaps for Tensors over Finite Fields with All Flattening
Ranks at Most Two}, companion preprint, 26 December 2026.
\href{https://hexagonmath.org/2612.08196v2}{Hexagon 2612.08196v2},
\href{https://doi.org/10.5281/zenodo.25648219}{doi:10.5281/zenodo.25648219}.

\bibitem{Rand} H.~Randriambololona,
On products and powers of linear codes under componentwise multiplication,
\href{https://doi.org/10.1090/conm/637/12749}{\emph{Contemp. Math.}
\textbf{637} (2015), 3--78}. Numbering from
\href{https://arxiv.org/abs/1312.0022v3}{arXiv:1312.0022v3}.

\bibitem{SS} G.~Solomon and J.~J.~Stiffler,
Algebraically punctured cyclic codes,
\href{https://doi.org/10.1016/S0019-9958(65)90080-X}{\emph{Inform. Control}
\textbf{8} (1965), 170--179}.

\bibitem{Spiizer} Y.~Spiizer,
Partial homogenization and the structure of optimal algebraic algorithms, preprint,
\href{https://arxiv.org/abs/2611.23622v1}{arXiv:2611.23622v1} (2026).

\bibitem{SLH} S.~G.~Stavrou, R.~M.~Low and N.~J.~Hernandez,
Rank classification of $2\times2\times2\times2\times2$ tensors over $\mathbb F_2$,
\href{https://doi.org/10.1080/03081087.2016.1155530}{\emph{Linear Multilinear Algebra}
\textbf{64} (2016), 2297--2312}.
\href{https://doi.org/10.1080/03081087.2017.1301873}{Corrigendum,
\textbf{66} (2018), 514--515}.

\bibitem{W} S.~Winograd, On multiplication in algebraic extension fields,
\href{https://doi.org/10.1016/0304-3975(79)90017-3}{\emph{Theoret. Comput. Sci.}
\textbf{8} (1979), 359--377}.
\end{thebibliography}
\end{document}